\pdfoutput=1
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The Euclidean Algorithm Is Not Optimal Among Its Peers},
  pdfauthor={Jason Davies},
  pdfsubject={A deterministic counterexample to the Main Conjecture for gcd},
  pdfkeywords={Euclidean algorithm, greatest common divisor, remainder, intrinsic complexity}}
\usepackage{enumitem}
\usepackage{fancyhdr}
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{localsearch}{Local search lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\rem}{\mathbin{\mathrm{rem}}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\fr}[1]{\left\{#1\right\}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\bitlen}{\operatorname{bits}}
\newcommand{\proofsource}[2]{\href{https://github.com/jasondavies/remainder-complexity/blob/6fcafccda07126e9d1d32d9be227937b0f6e31e7/#1}{#2}}
\newcommand{\seed}{\mathcal A}
\title{\bfseries The Euclidean Algorithm\\Is Not Optimal Among Its Peers}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\nolinkurl{jason@jasondavies.com}}}}
\date{13 December 2026}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We disprove Moschovakis's Main Conjecture for the greatest common
divisor. One fixed deterministic program with finitely many registers
computes $\gcd(a,b)$ using only remainders and zero tests. On positive
inputs it executes $O(L/\log(2+L))$ unit-cost instructions in the
worst case, where $L$ is the bit length of $\min(a,b)/\gcd(a,b)$.
This bound includes the search for operands, all unsuccessful
trials and the halt. In particular,
the number of remainder calls is $o(\log a)$ uniformly for $a>b\ge1$.

The program uses zero tests to select a short interval of the
Euclidean path and builds a table and a clock from a bounded
number of its entries. We formalise the result in Lean 4 for both
register programs and deterministic tail recursion.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} 03D15, 11A05, 68Q17, 11Y16.\par
\par}

\smallskip
\noindent\textbf{AI disclosure.} The mathematical development, Lean
proofs and manuscript were produced by AI under the author's direction.
Section~\ref{sec:checks} describes the provenance and scope of verification.

{\small\tableofcontents}

\section{Results}

Can one improve the worst-case order of Euclid's algorithm using
only its two primitives, remainder and the zero test? Van den Dries
and Moschovakis \cite[p.~390]{peers} posed this question.
Moschovakis's Main Conjecture \cite[pp.~2, 4, 188]{mosch} asserts
that for every such gcd algorithm there is an $r>0$ for which
infinitely many inputs $a>b\ge1$ require more than $r\log_2 a$
remainder calls. We give a counterexample in both the deterministic
register and recursive models of \cite[Chapter~2]{mosch}.

A program has finitely many lines and registers holding natural
numbers. An assignment copies a register or takes a remainder and
jumps to a specified line. A branch on zero chooses between two
lines. A halt returns a register or a remainder. There are no
numerical literals. A zero divisor is undefined. Each instruction
costs one unit, including the halt, regardless of operand size.
All logarithms are binary. Write $\bitlen(u)=1+\fl{\log u}$ for $u\ge1$.

\begin{theorem}[Deterministic worst case]\label{thm:worst}
One fixed deterministic register program computes $g=\gcd(a,b)$
on all natural inputs in either order. Let $t(a,b)$ be its worst
instruction count over arbitrary initial contents of the remaining
registers. For $a,b>0$ put $u_0=\min(a,b)/g$ and $L=\bitlen(u_0)$.
For some absolute positive integer $C$, the \emph{same program}
satisfies
\[
  t(a,b)\le 2^{C(p+1)}+\frac{\log u_0}{p}
  \quad\text{for every integer }p\ge1,
  \qquad
  t(a,b)=O\!\left(\frac{L}{\log(2+L)}\right).
\]
It also takes $O(1+\ell)$ instructions on all inputs, where $\ell$
counts Euclidean divisions, larger argument first, including the last
exact division. With $k$ registers the program translates to a
deterministic tail-recursive program with both stacks bounded
independently of the inputs, at most $t(a,b)$ remainder calls and
at most $(k+7)t(a,b)$ recursive machine transitions.
\end{theorem}

The program never receives $p$. For large $L$, taking
$p=\fl{(\log L)/(2C)}$ makes the first term $O(\sqrt L)$ and the
second $O(L/\log L)$. Since $u_0\le a$, we get $t(a,b)=o(\log a)$
uniformly in $b>0$, disproving the conjecture. The bound in $u_0$
is independent of the common factor and the first quotient.

We prove the following integer estimates, as in Lean, for absolute
positive integers $B_0,K_0$. In \eqref{eq:bits} we may use any
integer upper bound $u$ on $u_0$, a convenience for streams.
\begin{align}
 2^{p\max(0,t(a,b)-2^{C(p+1)})}
    &\le u_0 && (p\in\N,\ a,b>0), \label{eq:allrates}\\
 \bitlen(L)\,t(a,b)&\le B_0L &&(L=\bitlen(u),\ u\ge u_0,\ a,b>0), \label{eq:bits}\\
 t(a,b)&\le K_0(1+\ell) &&(a,b\ge0). \label{eq:euclid}
\end{align}

\paragraph{Comparison with earlier bounds.}
The formulation in \cite[pp.~390--394]{peers} takes $a>b>1$ and a
positive rational coefficient. Our result covers every positive real
coefficient. Every divisor is positive, so the convention $a\rem0=a$
is immaterial. The zero conditional suffices for all branches, and
the input map in \cite[(2F-1)]{mosch} can use just projections.

The earlier paper~\cite{earlier} obtained the order in \eqref{eq:bits}
for derivations with input-dependent operand choices. For each
$\varepsilon>0$ it also gave a nondeterministic finite-register
program with a successful computation using at most
$\varepsilon\log a+O_\varepsilon(1)$ remainder calls on every
$a\ge b\ge1$. The Main Conjecture for algorithms remained open.
Here one deterministic program beats every such coefficient for
large $a$, counting all search, failed trials and the halt.

For unrestricted generation a companion paper~\cite{packed} achieves
$O(L\log\log L/(\log L)^2)$. The optimal deterministic bound remains
open. Bshouty~\cite[Theorem~i, p.~3]{bshouty} obtained
$O(\log N/\log\log N)$ time for inputs at most $N$ on a random
access machine with shifts and indirect addressing. We build and read our
table with Euclid's primitives and a fixed number of registers.

\paragraph{How can remainders speed up arithmetic?}
A remainder never exceeds its dividend. The key is to shrink the
unit in which a register represents a number. Starting with a short
list of multiples of $x$ and their translates by $y$, the program
spends $2^{O(d)}$ instructions building a table and a clock for speed
$d$. Each successful restart then removes $\Omega(d)$ bits per
instruction on average over the preceding block. Sections~\ref{sec:arithmetic}--\ref{sec:improve} develop this
construction from ideas of \cite{fixed}.

\paragraph{Where does the list come from?}
Consider an interval of the Euclidean path on which the average
logarithmic decrease is small. Sections~\ref{sec:progression}
and~\ref{sec:mass} show that a bounded number of entries suffice
to construct the list in a bounded number of remainders. The bounds
are independent of the speed. Recomputing entries as needed, we can
enumerate all possibilities in time polynomial in the interval length.

\paragraph{How can the program find such an interval?}
It scans successive remainders and uses one zero test to choose
between two shorter intervals. Under a condition we call safety,
the selected interval accounts for at most half the logarithmic
decrease plus one bit. The program never tests for safety. It doubles
the length explored until one of its searches succeeds, without
knowing the input length or the speed needed.

Section~\ref{sec:deterministic} proves the theorem assuming the two
constructions. Section~\ref{sec:optimal} shows when Euclid is exactly
optimal. Section~\ref{sec:stream} compares one pass with two on a stream
of inputs. Appendix~\ref{sec:search} studies search without bisection.

\section{Finding a start deterministically}\label{sec:deterministic}

Start the Euclidean path at $v_0=a>v_1=b>0$, with $g=\gcd(a,b)$.
Write $v_j=a_jv_{j+1}+v_{j+2}$, $0\le v_{j+2}<v_{j+1}$, through
the last division. For $v_k>0$ the interval $[i,k]$ has length
$k-i$ and logarithmic decrease $D(i,k)=\log(v_i/v_k)$.

For an integer $H_0\ge2$, an \emph{opening list} for $x>y>0$ consists of
\begin{equation}\label{eq:openlist}
  x,2x,\ldots,H_0x,\qquad y,x+y,\ldots,H_0x+y .
\end{equation}
For example, take $H_0=2$ and the path $131,92,39,14,11,3,2,1,0$.
The list $4,8,\ 2,6,10$ for $x=4,y=2$ uses the entry $2$ and
\[
  92\rem11=4,\quad 92\rem14=8,\quad 39\rem11=6,\quad 131\rem11=10 .
\]
Here $m=\gcd(x,y)=2$ exceeds $g=1$. Every value generated by
remainders is a multiple of $g$, so $g\mid m$ and
$\gcd(b,\gcd(a,m))=g$. The cost of this cleanup matters too.

\begin{proposition}[Initialisation and descent]\label{prop:engine}
There are absolute integers $H_0,C_0\ge2$ and a fixed register program
with the following specification. Given \eqref{eq:openlist} and a
unary integer $d\ge 2^{60}$, it uses at most $2^{C_0(d+1)}$
instructions to return $m=\gcd(x,y)$ or prepare a calculation that
returns $m$ in a further
\[
               O\big(2^{C_0(d+1)}+\log(x/m)/d\big)
\]
instructions. The constants in the estimate are absolute. All the
data used in the further calculation are supplied by the preparation.
\end{proposition}

Unary counters allow increment, decrement, copy and zero test.
We implement them below, returning the original gcd if a counter
runs out of space. Budgets include constant simulation overheads.

\begin{proposition}[Bounded number of operands]\label{prop:sample}
For each fixed $H_0\ge2$ there are integers $C,E\ge1$ with the
following property. Let $p\ge1$ and $r\ge Cp$ be integers,
$n=2^r-8$, $v_{t+n+1}>0$ and
\begin{equation}\label{eq:localbound}
                   D(t,t+n)\le p2^r+2 .
\end{equation}
From at most $E$ of the $v_j$ with $t\le j\le t+n$, at most
$E$ further remainders suffice to obtain \eqref{eq:openlist}
for some $x>y>0$. Every divisor used and every listed value is
at least $v_{t+n}$. The rows for $x,y$ as integer combinations
of $v_t,v_{t+1}$ have nonzero determinant.
\end{proposition}

Three observations connect these propositions.
\begin{enumerate}
\item \emph{Acceptance is always sound.} Every generated value is a
multiple of $g$. A positive candidate dividing both inputs must equal $g$.
\item \emph{Local success is conditional.} Under \eqref{eq:localbound}
at a sufficiently high level, exhaustive search finds a list or the
answer. The determinant bounds the cost of cleanup.
\item \emph{The schedule guarantees time to finish.} Bisection
preserves the required decrease bound on a safe interval. Geometric
budgets let us reach such an interval and complete a reliable trial
even after unsuccessful attempts.
\end{enumerate}

\subsection{One zero test compares two stretches}

The following rule controls the logarithmic decrease on a subinterval
without measuring any quotient. For even $m\ge 0$ consider $[i,k]$
of length $2m+8$, with $v_{k+1}>0$. Set $j=i+m+2$. Form
\begin{equation}\label{eq:scan}
     R=\big(\cdots((v_i\rem v_j)\rem v_{j+1})\cdots\big)\rem v_k .
\end{equation}
If $R=0$ choose $[i,i+m]$. Otherwise choose $[j,j+m]$.
There are two omitted positions at the middle and six at the end.
To execute this rule store the initial pair, advance a copy to $j$,
save that pair too and continue the copy through $k$, reducing
one running value. It costs $O(m+1)$ instructions.

Call an interval \emph{safe} if
\begin{equation}\label{eq:safe}
               g v_i < v_k^2,
       \quad\text{equivalently}\quad D(i,k)<\log(v_k/g).
\end{equation}
Subintervals of safe intervals are safe. Safety is used only in the proof.

\begin{lemma}[Bisection]\label{lem:bisect}
On a safe interval, if $[t,t+m]$ is the choice above, then
\[
             D(t,t+m)\le \tfrac12 D(i,k)+1 .
\]
\end{lemma}

\begin{proof}
By the backward Euclidean recurrence,
$v_i=\beta v_{j-1}+\alpha v_j$ with integers $0\le\alpha\le \beta$ and $\beta>0$.
Indeed the coefficients start at $(1,0)$ at $i$, and moving the
basis one place to the right replaces $(U,V)$ by $(a_s U+V,U)$.
Thus
\begin{equation}\label{eq:coef}
 \beta v_{j-1}\le v_i\le 2\beta v_{j-1},\qquad
                  v_i\rem v_j=(\beta v_{j+1})\rem v_j .
\end{equation}

At each even offset $l-j$ of the scan, the running remainder has
the form $(b_l v_{l+1})\rem v_l$ for an integer $0\le b_l\le \beta$
satisfying
\begin{equation}\label{eq:contract}
               |b_l-\beta v_l/v_j|<2 .
\end{equation}
To see this, take $b_j=\beta$. At an even offset write
$x=v_l,\ y=v_{l+1},\ z=v_{l+2}=x\rem y,\ b=b_l$.
Let $r=(by)\rem x,\ u=\fl{by/x},\ s=r\rem y$.
Then $by=ux+r$ implies $uz+s\equiv0\bmod y$. Put
$b'=(uz+s)/y$. The next two reductions give
\[
       s\rem z=\big(b'(y\rem z)\big)\rem z,\qquad
       b'-bz/x=s/y-rz/(xy).
\]
Hence $|b'-bz/x|<1$. As $z/x<1/2$, $b'$ is a nonnegative
integer at most $b$, and \eqref{eq:contract} follows by induction
with $b_{l+2}=b'$.

The last offset $k-j=m+6$ is even. If $R=0$, then
$v_k/g$ divides $b_k$ since $\gcd(v_k,v_{k+1})=g$.
By \eqref{eq:safe} and \eqref{eq:coef},
$\beta\le v_i/v_{j-1}\le v_i/v_k<v_k/g$. Thus $b_k=0$ and
$\beta v_k<2v_j$. It follows that
\[
           v_i v_k \le 4v_{j-1} v_j\le 4 v_{i+m}^2,
\]
as required for the left choice.

If $\beta v_{k-6}\le v_j$, then \eqref{eq:contract} gives
$b_{k-6}<3$. One pair of reductions takes a coefficient at most two
to one at most one. With $b=1$ the running remainder is just $y$,
so the very next reduction gives zero. Thus $R\ne0$ implies
$\beta v_{j+m}>v_j$. In that case
\[
           v_j^2\le v_j v_{j-1}\le v_i v_{j+m},
\]
so $D(j,j+m)\le D(i,k)/2$. This direction needs no safety assumption.
\end{proof}

\begin{remark}
For an example take $i=0,m=2$ and let $v_1,\ldots,v_{12}$ be
consecutive descending Fibonacci numbers from $1346269$ down to
$6765$. With $v_0=2178309$ the scan starts at divisor $317811$,
gives $271443,75025,75025,0$ and stays at zero. With
$v_0=15640999$ only the first Euclidean quotient changes, from
1 to 11. The scan now ends at $4181$, picking the right interval.
Both examples satisfy \eqref{eq:safe}.

A zero without safety can be misleading. If $\beta$ is a multiple of
$v_j/g$, the very first remainder in \eqref{eq:scan} is zero, even
if the left interval accounts for nearly all the decrease. The schedule below allows for such choices.
\end{remark}

\subsection{Checking the opening list}\label{sec:cert}

At level $r\ge4$ let $n=2^r-8$, $A=v_t$, $B=v_{t+1}$ and
$z=v_{t+n}$. For the proof of reliability assume
\eqref{eq:localbound} and $r\ge Cp$, enlarging the constant $C$
in Proposition~\ref{prop:sample} to exceed $E+2$. Put
\[
 R=2^{(r+1)2^r+2},\qquad b_r=(r+1)((r+1)2^r+3).
\]
We have $A\le Rz$. The program computes $b_r$ by counters. It has
no need to compute $R$.

Search through lists of $2H_0+1$ binary remainder expressions of
depth at most $E$ with leaves in $v_t,\ldots,v_{t+n}$. Recompute
a leaf by Euclidean descent from $A,B$, stopping at an exact division
if necessary. On a zero divisor in an expression, copy the dividend.
Thus every result is at most $A$. Take the proposed first multiple
as $x$ and the proposed first translated value as $y$. Require
$z\le y<x$ and $y>0$.

\paragraph{Why a short check suffices.}
Every such $x,y$ has integer rows on $A,B$ of height (maximum
absolute coefficient) at most $2^{b_r}$. To see this, the rows
of $v_{t+j},v_{t+j+1}$ have heights at most $2^j A/v_{t+j}$.
At the next step multiply the bound by at most $1+a_{t+j}
\le 2v_{t+j}/v_{t+j+1}$. Thus every leaf has height at most
$2^n R\le(R+1)^2$. In a tree giving an output at least $z$,
remove the calls replaced by copies. Both operands of every
remaining productive call are at least its output, so each quotient
is at most $R$. This gives the bound
$(R+1)^{E+2}\le 2^{b_r}$.

Write $m=\gcd(x,y)$. We always have $g\mid m$. If the two rows
are independent with determinant $\Delta$, taking integer linear
combinations in the other direction also gives
\begin{equation}\label{eq:clean}
               m\mid |\Delta|g,\qquad
                     1\le|\Delta|\le 2^{2b_r+1}.
\end{equation}
Run up to $2b_r+1$ Euclidean divisions on $x,y$. If these suffice,
try to compute $\gcd(B,\gcd(A,m))$ with a limit of $8b_r+6$
divisions for each of the two descents. Accept the result if both
finish. It equals $g$ because $g\mid m$. Under \eqref{eq:clean}
even the sum of the two counts is at most $8b_r+6$. Each descent
starts with second operand at most $2^{2b_r+1}g$ and uses multiples
of $g$, and two steps at least halve the second operand.
Discard a timed-out trial.

If the first run did not finish, then $y>2^{b_r}m$, again by
halving. This forces independence. Indeed, if $(u,v)$ and $(w,s)$
are proportional rows for $x,y$, we have $uy=wx$ and $vy=sx$.
Then $y/m$ divides both $w$ and $s$, impossible. So
\eqref{eq:clean} holds and we can check the rest of the list.

To test $U=X+Y$ for $X>Y>0$, use
\[
      U>X,\qquad U\rem X=Y,\qquad U\rem Y=X\rem Y .
\]
When $U\le RX$ and $Y>R\gcd(X,Y)$ the test is exact. Indeed
$U=qX+Y$ with $1\le q\le R$, and $Y/\gcd(X,Y)$ divides $q-1$.
Apply this first to $x+y$ and then to each successive claimed
sum by adding $x$. The gcd stays $m$, the smaller summand is at
least $y$, and $U\le A\le Rz$. For $2\le j\le H_0$ test the
proposed multiple $V=jx$ by
\[
          V>(j-1)x+y,\qquad (jx+y)\rem V=y ,
\]
using the checked sums. This forces the quotient to be one.

\paragraph{Charging for search and preparation.}
Keep the last passing list or completed answer in a fixed enumeration.
Proposition~\ref{prop:sample} guarantees at least one success under
the hypotheses of reliability. The search has cost $2^{O(r)}$
on all windows. Indeed there are $n+1$ leaf codes, and if there
are $M$ codes at one depth there are $n+1+M^2$ at the next.
The number of expressions and the depth are fixed, so the number
of tuples is polynomial in $2^r$. Extracting a digit in this
encoding, recomputing a leaf, and running the Euclidean checks
all take polynomial time in $2^r$ even with unary counters.

Fix an integer $F\ge C+1+C_0(2^{60}+1)$ and put
\[
           q_r=\fl{r/F},\qquad d_r=2^{60}q_r .
\]
At positive score $q_r$ the preparation of
Proposition~\ref{prop:engine} at speed $d_r$ costs at most $2^r$,
since $C_0(d_r+1)\le Fq_r$. If the search selected a list, carry
out this preparation on it. When preparation returns $m$, perform
the two short cleanup runs just described. A local output, called
an \emph{offer}, consists of its score and either an answer or
the prepared registers together with $A,B$ for eventual cleanup.
At score zero we need no useful result.

\begin{localsearch}
On every window the local routine costs at most $2^{C_1(r+1)}$
instructions for an absolute positive integer $C_1$.
If $v_{t+n+1}>0$, \eqref{eq:localbound} holds and $q_r\ge p\ge1$,
it produces a \emph{reliable offer} of score $q_r$. This gives $g$
immediately or yields $m$ satisfying \eqref{eq:clean} within the
further cost of Proposition~\ref{prop:engine}.
\end{localsearch}
Indeed $q_r\ge p$ implies $r\ge Fp\ge Cp$, so the preceding checks apply. On arbitrary data we enforce the preparation deadline and
guard all unverified divisors against zero. The program need never
recognise reliability.

\subsection{Search schedule}

At stage $H=0,1,\ldots$ put $T=2^{H+1}$. Advance a fresh Euclidean
copy by $2T$ steps, returning the gcd if it ends. Otherwise $v_{2T+1}>0$.
For $h=H,H-1,\ldots,5$ take in turn
\begin{equation}\label{eq:paths}
   I_h=[i_h,i_h+n_h],\qquad
      i_h=T-2^{h+1},\qquad n_h=2^h-8 .
\end{equation}
The first interval starts at zero. From $I_h$ to $I_{h-1}$ the start moves
$2^h$ places to the right and the length roughly halves.

For each $I_h$ follow one path of subintervals from level $h$
down to level 5. At level $r$ the current interval has length
$n_r$. Take these steps.
\begin{enumerate}
\item Spend up to $2^{h-r}$ instructions on the local search.
If $2r\le h$ and the routine finishes, consider its offer. Keep
only an offer of highest positive score seen so far. A timeout
gives no offer.
\item If $r>5$, use \eqref{eq:scan} with $m=n_{r-1}$ to choose the
next subinterval. Indeed $n_r=2n_{r-1}+8$, and $n_{r-1}$ is even.
\end{enumerate}
If there is an offer at the end, try its immediate answer or
run its prepared calculation followed by the cleanup with $A,B$
saved from that level. Allow a fixed constant times $2^h$
instructions for the path, including this last attempt.
All divisions by unverified divisors have a zero guard.
Test any final candidate for positivity and divisibility of both
original inputs before returning. Every datum is a multiple of $g$,
including on an unreliable path, so acceptance is always correct.
Abandon an unsuccessful path and proceed to the next. A stage
whose attempts all fail is followed by the stage with $H$ increased
by one. Ordinary Euclid guarantees termination.

There is no test of whether $I_h$ is safe. The sums of the lengths
and the trial budgets on this path are both $O(2^h)$. All paths
in the stage together cost $O(T)$. An independent copy of Euclid
may run at one division per simulated instruction to ensure the
bound $O(1+\ell)$.

\paragraph{Implementing the deadlines.}
Represent a counter by two heads on the original Euclidean path.
Each head holds two successive values. The difference of the head
indices is the counter value, initially zero. Advance one head to
increment, the other to decrement. If either reaches the end,
return the gcd. Since the first entries strictly decrease, comparing
them tests equality of positions (Section~\ref{sec:arithmetic}).
Reset and copy take constant time.

Keep a head at the outer start and advance it by $2^h$ between paths.
A bisection needs only the current start and a fixed number of copies.
Obtain both outer and inner sizes by halving successive powers of two
down to 32. Double the trial budget from one down each path.
To repeat an operation, decrement a copy of its count. Thus unary
halving and doubling cost linear time in the value being changed,
covered by the same geometric sums. Level arithmetic costs a polynomial
in $h$ per path, absorbed by $O(2^h)$. Simulate each trial instruction,
including unary control, with constant overhead and decrement a separate
budget. The nesting depth, number of counters and trial storage are fixed.

\subsection{Proof of the worst-case bound}\label{sec:worst}

After testing for a zero input, compare the arguments and take
one Euclidean step with the larger first. If the remainder vanishes,
return the smaller. Otherwise use the resulting decreasing pair
for the stage schedule, with $v_0=\min(a,b)$ and the original gcd
$g$. Put $\lambda=\log(v_0/g)$.

Fix an integer $p\ge1$ only for the analysis. Suppose a stage $H$
satisfies $\lambda\le p2^H$ and $H-p\ge5$. If Euclid has not
already finished, then
\[
             \log(v_T/g)\ge T/2=2^H ,
\]
since $v_{s+2}<v_s/2$ and $v_{2T}\ge g$.
There is a first safe interval $I_h$ in \eqref{eq:paths} with
\[
            h\ge H-p,\qquad \log(v_{i_h}/g)\le p2^h .
\]
Indeed this last logarithmic bound holds at $H$. If an interval
is unsafe then
$\log(v_{i_h+n_h}/g)\le\tfrac12\log(v_{i_h}/g)$.
Since the next start is farther right, the bound persists.
Reaching level $H-p$ by unsafe intervals alone would give
$\log(v_T/g)\le p2^{H-p}<2^H$, a contradiction.

From this safe $I_h$, Lemma~\ref{lem:bisect} gives at every level
$5\le r\le h$ of its path with selected left endpoint $t$
\begin{equation}\label{eq:short}
                D(t,t+n_r)\le p2^r+2 .
\end{equation}
The additive constant follows by summing a geometric series.
Put $r_*=Fp+5$. If
\[
            H\ge p+2r_*+C_1(r_*+1),
\]
the search at level $r_*$ is eligible and fits its budget $2^{h-r_*}$.
By the local search lemma the retained offer has score at least $p$. Whatever
its level $r$, it is reliable by \eqref{eq:short}, and $2r\le h$.

For an offer needing a final calculation we have
$\log(x/m)\le\log(v_{i_h}/g)\le p2^h$ and $d_r\ge p$.
Its cost, including cleanup, is bounded by an absolute constant times
\[
                2^r+p2^h/d_r+b_r+1=O(2^h).
\]
Indeed $(r+1)^2\le4\cdot 2^r$ gives $b_r=O(2^{2r})$.
Thus a sufficiently large fixed path budget covers all costs on this
path, independently of $p$. An earlier return on any path is correct.

It follows that for absolute positive integers $A,D$, the program
finishes within $D(2^H+1)$ instructions whenever
$H\ge A(p+1)$ and $\lambda\le p2^H$. The bound includes all
preceding stages. For \eqref{eq:allrates}, take an arbitrary
$P\in\N$, put $p=2DP+1$ and let $H$ be the first such stage.
If $H=A(p+1)$ then $t\le 2^{C(P+1)}$ for an absolute $C$.
Otherwise $p2^{H-1}<\lambda$, so $P(t-D)<\lambda$.
Enlarge $C$ to absorb $D$. This proves \eqref{eq:allrates} at $P$.

To get \eqref{eq:bits}, set $j=\fl{\log L/(C+1)}$ and take
$P=j+1$. Then
\[
  \bitlen(L)\le(C+1)P,\qquad
  P\,2^{C(P+1)}\le 2^{j+C(j+2)}\le 2^{2C}L .
\]
Since $\lambda\le L$, we may take $B_0=(C+1)(2^{2C}+1)$.
The separate race with Euclid gives \eqref{eq:euclid} and also
handles all zero arguments.

Finally, make one internal function symbol for each line with the
registers as arguments. A nonterminal line calls its successor in
tail position, passing the new register contents. A zero test selects
the appropriate call. A halt returns its designated argument.
Give the entry call the inputs and any copies needed to fill the
argument list. There is one body per symbol. Under call-by-value
evaluation this translation makes exactly the same remainder calls.
It has uniformly bounded stacks since the arguments contain no
internal calls and the calls themselves are in tail position.

In fact, suppose the register computation executes $N$ instructions
including the halt, $c$ remainders and $s$ zero tests. The number
of transitions in \cite[Table~1, p.~75]{mosch} is exactly
\begin{equation}\label{eq:ticks}
               (k+2)N+3c+5s+1\le(k+7)N .
\end{equation}
For each visited line there is one composition transition,
$k$ argument passes and one internal call. Each remainder replaces
a pass by a composition, two passes and an external call. Each
zero test adds a conditional, the composition, pass and external
call for the test, and the choice of branch. There is a final pass
for the return, with the same extra charge for a remainder. Since
$c+s\le N$ and the halt is never a zero test, the inequality follows.
This proves Theorem~\ref{thm:worst}.

\begin{corollary}[Three instruction types suffice]\label{cor:copies}
With the same $k$ registers and at most $t(a,b)+1$ instructions,
a fixed table can compute the gcd using just a remainder assignment
with a jump, a branch on zero and a halt returning a register.
Only the two inputs need be initialised. Every read is defined.
\end{corollary}
\begin{proof}
Keep a map from the $k$ register names to the $k$ physical slots as
part of the line label. Initially name 1 refers to slot 1 and all
other names to slot 0. Each named slot holds its intended value.
To copy, change the destination's reference in the next label and
branch on the source with both exits leading there. For a remainder
assignment the other $k-1$ names leave a slot free. Choose it at
compile time, read both operands before writing the result and
redirect the destination there. Zero tests and returns use the
referenced slot. A terminal remainder uses an assignment and a
further halt. Starting with $n$ lines gives at most $nk^k+1$ lines.
\end{proof}

\section{Control of the arithmetic}\label{sec:arithmetic}

We prove Proposition~\ref{prop:engine} in three steps. This section
builds arithmetic at a fixed speed. Section~\ref{sec:block} uses it to
reduce a pair while preserving its gcd, and Section~\ref{sec:improve}
supplies the initial registers and restarts the calculation.

A signed quantity is a displacement from a large positive centre.
For example, if the quotient is one, taking the remainder of $U+x$
by $V-y$ adds the displacements and moves the centre to $U-V$.
Pairs of consecutive Fibonacci numbers provide a clock of decreasing
centres. A table encoded by the Chinese remainder theorem supplies
short integer combinations and estimates of quotient digits.
We give the constructions of \cite{fixed} explicitly, including
the deterministic choice of a quotient.

We can compare displacements at a common centre and positive unit
by comparing their encodings. For $x,y>0$,
\[
 x<y\quad\Longleftrightarrow\quad r=x\rem y>0\quad\text{and}\quad r\rem x=0 .
\]
Indeed a positive multiple of $x$ no larger than $x$ must equal $x$.
Check zeros separately.

\subsection{Representations and layers}
For positive integers $d,n$ put
\[
 D=2^d,\quad A=D^n,\quad B=A^8,\quad K=A^4 B^{127},
 \quad J=B^{128}.
\]
Here $D$ is the radix for division, $B$ bounds the table encoding,
and $K,J$ set the scales of the two stages.
We use $d\ge2^{60}$ and $n\ge8$ chosen below, with
$n=2^{O(d)}$. One block consists
of a main stage at scale $Z=Kx$ and possibly a reader at scale
$Z=Jw$. Its input is prepared for integers $x>y>0$. Its output will be
their gcd, or a fresh setup for another pair $w>y'>0$ with the same
gcd and $B^{64}w<x$.

In each stage the clock moves down by 64 Fibonacci indices per layer.
At index $i$ use
\[
  e_j=F_{j+512}Z/2^{24},\quad
  V=e_{i+1},\quad V_-=e_i,\quad H=2^{24}V,\quad
  \omega(W)=2^{16}W/B^{24}.
\]
Here $F_0=0,F_1=1$ and $F_{i+2}=F_{i+1}+F_i$.
A raw value $z$ with $|z|\le Z$ is held as $H+z$.
A word $u$ with $|u|\le B^2$ is held in two registers as
$H+u\omega(W)$ for $W=V,V_-$. Words can be real numbers.
These formulas describe the values, including signed differences,
in the analysis. All physical registers are natural numbers.
The initial values are integral by Section~\ref{sec:improve}.
Thereafter each physical formula uses guarded remainders of
integers, so the resulting encodings remain integral.

Table~\ref{tab:representations} records what must be available when
a layer or stage begins. The renewal step in the last row supplies
the initial data for the first block.

\begin{table}[htbp]
\centering
\caption{Register contents and invariants in Sections~\ref{sec:arithmetic}--\ref{sec:improve}.}
\label{tab:representations}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.12\linewidth}p{.405\linewidth}p{.425\linewidth}@{}}
\toprule
 & Stored values and bounds & Preparation and update \\
\midrule
Raw & $H+z$ with $|z|\le Z$.
 & Start with the input pair at the opening centre. Each layer
 encodes its raw outputs at the next centre. \\[3pt]
Word & $H+u\omega(W)$ for both $W=V,V_-$, with $|u|\le B^2$.
 Both registers are integral even for fractional $u$.
 & Setup supplies constants. The opening conversion gives $1,y/x$.
 A layer updates both encodings together. \\[3pt]
Clock & Pairs of adjacent positive Fibonacci terms on each track,
 including the masks in \eqref{eq:masks}.
 & Setup or transfer supplies the pairs. Each layer moves every
 track to $i-64\ge1$. \\[3pt]
Main stage & Raw $u,v$ and words $\lambda u,\lambda v$ with
 $0<v<u\le x$ and $1\le\lambda u\le D$.
 & Start at $(x,y)$ with $\lambda=1/x$. Short combinations preserve
 the gcd. A small enough positive $w$ triggers transfer. \\[3pt]
Reader & The main stage supplies multiples of $w$ and combinations
 of $c,w$ for $0<B^{64}w<x$. The scale is $Jw$.
 & Recover $c\rem w$ without storing the full quotient. Return $w$
 or complete the next main pair at its new centre. \\[3pt]
Renewal & Scaled copies of the list $\pi(x,y)$ of
 Section~\ref{sec:improve}, all with the same $x>y\ge0$.
 & Start with the opening list. Apply the same choices to every
 copy to return the gcd or renew with a common smaller pair. \\
\bottomrule
\end{tabular}
\end{table}

Write primes for the next index $i-64\ge1$. From $F_{j+2}\ge2F_j$
for $j\ge1$ we have
\[
             V\ge V_-\ge2^{100}Z,\qquad V\ge256H' .
\]

\begin{lemma}[One layer]\label{lem:layer}
Given the clock described below and the constant words $1,B$, the
following operations take a bounded number of instructions, with
results at the next index.
\begin{enumerate}
\item Retain, add or subtract values of the same kind.
\item Multiply a word by a nonnegative integer word. Multiply raw
$z$ by a nonnegative integer word if $2B^{16}|z|\le Z$.
For multiplication of raw $z$ by the fixed $B$ it suffices that
$|Bz|\le Z$.
\item For a nonnegative word $u$ and $s=1$ or $B$ produce
$\fl{u/s}$ as a word. For an integer word address $j$ produce
the integer word $f(j)$ from a finite table specified below.
\end{enumerate}
Inputs and outputs must fit their stated ranges. Any fixed number
of operations can be performed in parallel in a layer, including
retaining a fixed list of constants. The cost per layer can depend
on these counts. It is independent of $d,n$ and the table size.
\end{lemma}

\paragraph{Shifting, adding and subtracting.}
We first form all results at the temporary centre $32V$. The next
two subsections give multiplication, floors and table access. We
finish the proof by moving every output to the next clock index.

Include in the clock the positive multiples
\begin{equation}\label{eq:masks}
     (ma+b)V,\quad 0\le a\le2^{26},\quad 1\le b\le2^{26},
\end{equation}
for
\[
  m\in\{0,B,B^8,B^{15},B^{15}+1,B^{16},B^{16}+1,
                 F_{63},F_{64},F_{65},R,R+1\}.
\]
Here $R$ is the table parameter. Include the same multiples of $V_-$.

For $|z|\le V$ we can translate from a large centre $U_0$ to a
smaller one $U_1$ or reverse the sign by
\[
 (U_0+z)\rem(U_0-U_1)=U_1+z,\qquad
 (U_0+U_1)\rem(U_0+z)=U_1-z.
\]
It suffices that $U_1\ge2V$ and $U_0\ge2U_1+3V$. The necessary
differences and sums here are among \eqref{eq:masks}.
Thus two translated inputs give
$(96V+x)\rem(64V\mp y)=32V+x\pm y$.
A nonnegative raw value is available without a centre as
$(H+z)\rem H$. For $3\le b\le2^{20}$, $m$ from the displayed list
and $|z|,|mz|\le V$, the quotient in
\begin{equation}\label{eq:amp}
        ((2m+1)bV)\rem(2bV+z)=bV-mz
\end{equation}
is exactly $m$. This supplies fixed multiplication, including
$32V+Bz$ from the translated displacement $-z$.

\subsection{Multiplication and floors by a quotient probe}

Changing a divisor by $\delta'$ changes the remainder by $-q\delta'$
if the quotient $q$ stays fixed. We choose a dividend that leaves
room for this perturbation, then cancel a known part of $q$.

For $u\ge0$ and $s=1$ or $B$, take a known positive integer $l$
and a divisor $D_0=\Omega-\delta$ with
\[
 \Omega\in\{65536V,4096V\},\qquad
 ls\delta=u\Omega,\qquad 16(u+2)^2\le ls .
\]
For the word floor, $\Omega=65536V$ and $ls=B^{16}$. For multiplication
by an integer and for a table read, $s=1$ and $u$ is integral.
There are two available dividends
$A_0=(l+1/4)\Omega,\ A_1=A_0+\Omega/2$.
Put $p=\fl{u/s}$. Then $16(p+2)\delta\le\Omega$, by multiplying
the size inequality by $\Omega$ and using $(p+2)u\le(u+2)^2$.
In particular $15\Omega/16\le D_0\le\Omega$.

Try $A_0\rem D_0$ and keep $A_0$ if the result is in
$[\Omega/8,7\Omega/8]$, using the clock for the comparisons.
Otherwise use $A_1$. Indeed, for a low residual, adding $\Omega/2$
puts it in the interval. For a high residual, adding $\Omega/2$
and subtracting $D_0$ does so. With the selected dividend $A_i$
and $q=\fl{A_i/D_0}$ this gives
\[
 512V\le A_i-qD_0,\qquad A_i-qD_0+256V\le D_0 .
\]
Furthermore
\[
 A_i-(l+p)D_0
   =\left(\fr{u/s}+\frac{2i+1}{4}\right)\Omega+p\delta
    \ \in\ [0,2D_0).
\]
If $u/s$ is integral the residual in this formula is already below
$D_0$. Thus $m=q-l$ is $p$ or $p+1$, and equals $p$ at every exact
integer.

\paragraph{Extracting the product.}
Use the \emph{same} offset $l$ for both dividends in the probe.
For a displacement $\delta'$ with $|\delta'|,|q\delta'|\le V$ the
formula is
\begin{align*}
 R_1&=((A_i+64V)\rem(D_0+\delta'))\rem(A_i\rem D_0),\\
 R_2&=((2l+1)96V)\rem(192V+\delta'),\\
 R_2\rem R_1&=32V+m\delta'.
\end{align*}
In the first line the inner quotients are both $q$, by the
two margins, and $R_1=64V-q\delta'$. The second gives
$R_2=96V-l\delta'$ by \eqref{eq:amp}. Their difference is
in $[30V,34V]$, so the last quotient is one.
For a floor or product use $\Omega=65536V$, $ls=B^{16}$,
giving $\delta=B^8 u\omega(V)$. Formula~\eqref{eq:amp} makes
$D_0$ and $3\Omega-\delta$ from the first word register.
Then $(3\Omega-\delta)\rem(2\Omega-\delta')=D_0+\delta'$.
Take $\delta'$ to be either displacement of the word $1$ for
a floor, or of the other factor for a product. A raw factor
uses its single displacement. The bounds hold since
$q\le 2B^{16}$ and $B^{20}|v\omega(W)|\le V$ for legal words $v$. For an integer multiplier, including a table entry,
this gives the required product directly.

\paragraph{Correcting the floor.}
Use both word units as
$\delta'$ to obtain the word $m$. Form $ms$ and compare with $u$.
Subtract one from $m$ just when $ms>u$. Since $B^2/s$ is integral,
$m\le B^2/s$ even at the top of the range. Comparisons are made after
retaining the other words through the same layers. Three layers suffice
for a floor, and an extra bounded number of calls for all tests.
One can also make the correction in the same layer. Probe with
the displacement of word $s$ to obtain $32V+ms\omega(V)$, and
compare it with $32V+u\omega(V)$ obtained by translation. If the
estimate is high, use offset $l+1$ instead of $l$ when probing the
two word units. Both offsets are present in the clock.

\subsection{Accessing the table}

We encode the table in one integer. The address selects a modulus,
and a remainder recovers the entry at a scale suitable for the probe.

For a nonnegative integer table $f$ on $0\le j<N$ let $P=N!$. Take $R$
a sufficiently large power of two and set
\[
 U=16R,\qquad c_0=P+1-(U\rem P),\qquad m_j=U+c_0+Pj .
\]
A prime dividing two moduli would divide $P$, while each modulus
is one modulo $P$. Require
\[
  64(c_0+Pj)\le U,\qquad 16(f(j)+2)^2\le R,\qquad 65536f(j)\le U .
\]
Choose $0<T<\prod_j m_j$ by the Chinese remainder theorem, with
$T\rem m_j=8R+f(j)$. We take $n$ large enough that $U\mid B$
and $T\le B$. Put $\Omega=65536V$, $\sigma=\Omega/U$ and
$h=B^{24}P/U$. Two special clock registers at this index hold
\[
               ((2h+1)U+c_0)\sigma,\qquad T\sigma .
\]
From the first register for $j$ obtain $2\Omega-j\omega(V)$
by translation and a sign change. Dividing the first special register
by this divisor gives $m_j\sigma$ as remainder. Indeed
\[
    ((2h+1)U+c_0)\sigma-h(2\Omega-j\omega(V))=m_j\sigma,
\]
and the right hand side is positive and at most
$(65/64)\Omega<2\Omega-j\omega(V)$. Reducing the second special
register by this remainder gives $32768V+f(j)\sigma$.

Now use the preceding probe with $\Omega$ there replaced by $4096V$,
$l=R$, $s=1$, $u=f(j)$. The displacement $\delta=f(j)\sigma$
is at most $V$. Change sign and translate to $4096V-\delta$.
For either displacement $\delta'$ of the word 1, form
\[
     (10240V-\delta)\rem(6144V-\delta')=4096V-\delta+\delta'.
\]
This supplies the perturbed divisor. Since $R\le B$, the word
bounds give $|q\delta'|\le V$. Thus we recover the two output
displacements for $f(j)$ with a bounded number of calls independent
of the number of entries.

\subsection{Advancing the clock}

It remains to update the clock and recode the outputs of the layer.
Include the two special registers also at $V_-$, and one more pair
given by $2e_j-F_{j+448}Z$ at $j=i+1,i$. The first of these
last two is $2V-H'$. Every pair is made from adjacent terms of a
positive increasing Fibonacci sequence. For the last pair,
positivity follows from the 64-index gap, and monotonicity follows
by the recurrence and positivity at the preceding index. One
remainder moves a pair back by one index, so 64 remainders advance
a pair to its new position. This is a bounded operation on the whole
clock since its number of tracks is fixed in \eqref{eq:masks} and
the two additions above.

For a raw output translate from $32V$ to $2V$. For a word use
\[
          V'=F_{63}V-F_{64}V_-,\qquad
          V_-'=F_{65}V_--F_{64}V
\]
by inversion of 64 Fibonacci steps. For the corresponding linear
combinations of two displacements $x,y$ use \eqref{eq:amp} twice
and then
\[
                   (5V-lx)\rem(3V-my)=2V+my-lx .
\]
Here $l,m$ are the required Fibonacci coefficients. The two products
have magnitude at most $V/8$ by $F_{65}\le2^{65}$ and the word bound.
For either kind of displacement $z'$ the final operation is
\[
                    (2V+z')\rem(2V-H')=H'+z'
\]
since $|z'|\le V'$ and $256H'\le V$. Keep the old data until all
new registers have been formed. Only a fixed number of temporary
registers is needed. This proves Lemma~\ref{lem:layer}.

\subsection{The two rows and the division digit}

For $0\le X,Y\le D^2$ let $a=\fl{D^8X}$, $b=\fl{D^8Y}$,
$I=aD^{12}+b$. The table has $N=5D^{24}$ places, five per cell.
Unused entries are zero. We give a rule using finite integer
calculations for all entries, including at the edges.

For $1\le X\le D$ and $0\le Y\le X$, the first four places at
$5I,\ldots,5I+3$ give $p,q,r,s$ with
\begin{equation}\label{eq:rows}
  0\le p\le q\le D^3,\quad q\ge1,\quad
  0\le s<q,\quad 1\le r\le p+1,\quad qr-ps=1,\quad
  |qY-pX|<1 .
\end{equation}
To compute them, when $D^8\le a\le D^9$ and $0\le b\le a$,
search for coprime $p,q$ in the indicated ranges with
$D^3|qb-pa|\le a$. Comparing the $D^3+1$ fractional parts of
$j b/a$ in $D^3$ equal intervals gives such a pair, after cancelling
a common divisor. Since $X,Y$ differ from $a/D^8,b/D^8$ by less
than $1/D^8$, the error in \eqref{eq:rows} is at most
$D/D^3+2D^3/D^8<1$. Take $s$ with $ps\equiv -1\bmod q$
and $r=(ps+1)/q$. This includes the case $q=1$, with $s=0$, $r=1$.
The other row always satisfies
\[
        q|sY-rX|\le s|qY-pX|+X,\qquad |sY-rX|<2X.
\]

For $1\le X\le D$ and $0\le Y\le D^2$ the fifth place gives
$k=\fl{b/(a+1)}$. Indeed
\[
   \frac b{a+1}\le\frac YX\le\frac{b+1}a,\qquad
   \frac{b+1}a-\frac b{a+1}\le\frac{1+D^2}{D^8}<1 .
\]
So $k$ or $k+1$ is the quotient. Choose $k+1$ just when
$(k+1)X\le Y$. The same test works on words $hX,hY$ with
$h=1$ or $B$ using their common scale directly. The bin calculations
use the floor by $h$ after multiplying by $D^8$.
All address calculations and the trial product fit since
$D^{32}\le B$ and $(D^2+1)Dh<B^2$.

\paragraph{Encoding size.}
Take $M=D^{12}+1$ as a uniform upper bound for all entries and put
\[
  b=6+N^2+N+2+16(M+2)^2+65536M,\qquad R=2^b .
\]
These choices give all the required inequalities since
$P\le N^N\le 2^{N^2}$, $c_0\le P+1$ and $N+2\le 2^{N+2}$.
The moduli are at most $2U$, so $\log T\le N(b+5)$.
We can take $n=8+(b+4)+2^{C_4(d+1)}$ with $C_4$ an absolute
integer large enough that $2^{C_4(d+1)}\ge N(b+5)$.
In particular $U=2^{b+4}\mid B$ and $T\le 2^n\le B$.
Section~\ref{sec:improve} constructs all these data in
$2^{O(d)}$ instructions.

\section{A block preserving the gcd}\label{sec:block}

\subsection{Short combinations}

In the main stage write $u,v$ for the current raw pair and
$X=\lambda u,\ Y=\lambda v$ for the corresponding words. Maintain
\[
       0<v<u\le x,\qquad \lambda>0,\qquad 1\le X\le D .
\]
Initially take $u=x,v=y,\lambda=1/x$. The opening conversion from
raw data to words is given below. In a round obtain the rows
\eqref{eq:rows} and compute, in both representations,
\[
 z=|qv-pu|,\quad c=|sv-ru|,\qquad
 V_z=\lambda z,\quad V_c=\lambda c .
\]
Choose signs by comparison. The individual products fit by the
bounds on the coefficients, $2B^{16}x\le Kx$ and $D^{32}\le B$.
We have $V_z<1,\ z<u,\ c<2u$.
By the determinant condition $\gcd(z,c)=\gcd(u,v)$, including zero
coordinates. If either is zero, extract the other and finish.

Test $B^{64}z<x$ by 64 fixed raw multiplications and a comparison,
retaining $x$ throughout. These multiplications fit in $Kx$.
If the test succeeds take $w=z$ and keep $c$ for the reader.
Otherwise multiply $V_z$ by $D$ until $S=D^h V_z\ge1$.
Then $1\le S<D$ and $h\ge1$. We need the remainder of $c$ by $z$
and its normalised version.

\paragraph{Division.}
Starting with $V_c$ as dividend, use $h+1$ quotient digits with
fixed divisor $S$. At each step compute the residual by subtraction
and multiply it by $D$ for the next dividend. The first dividend
is at most $2D\le D^2$, and all later ones are below $D^2$.
With digit $k$ update a raw accumulator by $M\gets DM+kz$ starting
at zero. For loop control retain the initial word $V_z$ and multiply
it by $D$ once per additional digit until it equals $S$.
At the end
\[
       D^h V_c=QS+R_0,\quad
       M=Qz,\quad Q=\fl{c/z},\quad
       R_0=D^h\lambda(c-Qz),\quad 0\le R_0<S .
\]
These identities follow by induction on the number of digits.
Every intermediate product in the accumulator is at most
$Qz\le c<2x$ and $2B^{16}\cdot 2x\le Kx$.
If $c-M=0$, finish with $z$. Otherwise continue with
$(z,c-M)$ and words $(S,R_0)$, preserving the gcd. This includes
$c<z$ and $Q=0$.

After completed rounds with total normalisation count $e$ we have
$\lambda=D^e/x$. Every nonfinal round has $z\ge x/B^{64}$, hence
$D^{512n-e}V_z\ge1$ and $e+h\le512n$. Thus there are at most
$512n+1$ rounds and at most $512n$ normalising multiplications.
All the operations, including comparisons, are controlled by the
actual registers. Neither the exponent $e$ nor $\lambda$ has to be
computed separately.

\subsection{Recovering a remainder without a quotient bound}
Suppose $w=z>0$ passed the test $B^{64}w<x$. We need
$y'=c\rem w$ on the next main centre $H_*$, where
$0<H_*\le Jw/64$. We may test the bare remainder immediately and
return $w$ if it is zero. In general the quotient $c/w$ can be much
larger than any word.

The difficulty is to add the new centre to the bare remainder.
We first replace $c$ by a number congruent to it modulo $w$ whose
quotient by $w$ has at most 128 base-$B$ digits. Recovering those
digits will let us introduce $H_*$ in the last remainder operation.

Put $Z_R=Jw$, $\widehat H=\nu Jw$ and $L_0=1024\widehat H$,
where $\nu$ is the opening Fibonacci coefficient defined below.
For $0\le j<128$ put
\[
 t_j=\fr{B^jc/Z_R},\quad
 \lambda_j=
 \begin{cases}
     0&\text{if }1/4\le t_j\le3/4,\\
     1/2&\text{otherwise,}
 \end{cases}
 \quad T_j=\fr{t_j+\lambda_j}.
\]
We obtain $Z_j=T_jZ_R$ as a bare value from
$(B^j c+\lambda_j Z_R)\rem Z_R$, testing the unshifted residue
against $Z_R/4$ and $3Z_R/4$ to choose the shift.
Remember whether the original fraction was low, central or high.
There are just 128 such flags.
For $\delta'$ equal to zero or one of the two opening reader word
units we can prepare
\[
    (1024\nu B^j c+\lambda_j L_0+\delta')\rem L_0
           = T_jL_0+\delta' .
\]
Put $V_j=T_jL_0$. Select $\rho=1/8$ if
$(BL_0)\rem V_j<L_0/16$, and $\rho=0$ otherwise. Then
$P_\rho=(B+\rho)L_0$ has the same quotient $q_j=\fl{B/T_j}$
by $V_j$, with residual at least $L_0/16$. As $B\le q_j\le5B$
and $q_j\delta'\le\widehat H$, the following two inner remainders
have the same quotient. Their difference gives
\[
       (P_\rho\rem V_j)\rem
       ((P_\rho-\widehat H)\rem(V_j+\delta'))
       =\widehat H+q_j\delta' .
\]
Indeed the smaller residual is at least $62\widehat H$ and the
difference is at most $2\widehat H$.

Use the division procedure with the common scale $B$, starting with
dividend $B$ and divisor $q_j$. This time accumulate the integer
quotient as a word. Take one digit and then $8n$ additional digits,
controlled by a word starting at 1 and multiplied by $D$ until it
equals $B$. This gives $m_j=\fl{B^2/q_j}\le B$.
From $0\le B-q_jT_j<T_j$ we have
\[
               BT_j\le B^2/q_j< BT_j+1 .
\]
The correction is made by comparing $Z_j$ with $m_j Z_R/B$.
Obtain the latter by multiplying raw $w$ by word $m_j$, then by
the fixed $B$ a further 127 times and extracting the result. All
these values are at most $Z_R$. Subtract one from $m_j$ exactly
when $Z_j<m_j Z_R/B$. This gives $\fl{BT_j}$ even at a boundary.

For $j=0$ keep this digit. For $j>0$ subtract $B/2$ in the low
case, add $B/2$ in the high case and keep the digit in the central
case. Since $B$ is even, the resulting digits are the 128 base-$B$
digits of $m=\fl{JT_0}$. Accumulate $mw$ as a raw value by Horner's
rule with multiplier $B$, adding the digit times $w$.
As $Z_0=mw+y'$ with $y'=c\rem w$, the last call is
\[
                      Z_0\rem(mw-H_*)=H_*+y'.
\]
To justify it, $Z_0\ge Z_R/4$ and $w,H_*\le Z_R/64$ imply
$0<H_*+y'<mw-H_*$. The new pair $w,y'$ has the desired gcd.

\subsection{Clock and space accounting}\label{sec:clock}
Use a common capacity $t=2^{30}n$ layers for each stage,
$i_0=1+64t$, $i_1=i_0-64\cdot400$, and
$\nu=F_{i_0+1+512}$. These choices give
\[
         \nu\le 2^{64t+514}\le A,\qquad
         4\cdot1024\nu B^{127}\le K,\qquad 64\nu K\le J.
\]
The main input consists of the opening main clock, the constant
and changing words, and $x,\nu Kx+x,\nu Kx+y$. These last two
registers encode raw $x,y$. Use 400 opening layers to multiply
raw $y$ separately by the two integer coefficients of the word
units at index $i_1$, relative to $x$. Each coefficient is at most
$K$ by $\nu\le A$. The results at that index are exactly the word
$y/x$. Retain $x,y$ through the conversion and use the word 1 for
the other coordinate.

Here are generous depth bounds to make the layer counts explicit.
Computing bins, accessing all five entries, testing the next quotient
and obtaining the residual use fewer than 32 layers. For example the
bins take four, the address and lookup take five more, then the
increment, trial product, final product and subtraction take four.
All five entries can be obtained in parallel. Allow 256 layers per
round for the rows, zero and threshold tests and final subtraction,
and 64 per normalisation or division digit, including loop control.
The two preparations at the beginning and end need at most 400 layers
each. The main stage therefore uses at most
\[
       800+256(512n+1)+64(3\cdot512n+1)<t
\]
layers. The reader, processing one position at a time, uses at most
$128(64(8n+1)+256)+400<t$. Bare values between operations need
no clock. Stages may finish at any tick. Only the end of the opening
conversion is required to be at a specified index.

All lists of physical formulas in a layer have fixed length. In
particular long loops retain their state and overwrite their temporary
data at each iteration. Constant depth calculations on a fixed
number of outputs can be expanded into fixed lists of operations,
retaining intermediate data as necessary. Any fixed number of
additional words can be copied in parallel without changing depth.
The instruction count per layer then changes by a fixed factor.
There is no array addressed by an unbounded register index in the
program. The only table access with a variable address is through
the clock formulas.

\section{Supplying all the initial registers}\label{sec:improve}

The speed is fixed for the duration of one fast calculation.
First we show that the block can restart with these same parameters.
Then we construct its initial registers by another use of remainder
arithmetic. In particular there is no table of precomputed integers
in the program.

\subsection{Restarting the block}

Every initial physical register of a clock or a word unit is a
positive integer multiple of the scale unit ($x$ or $w$). Indeed
$2^{24}U$ and $256B^{24}$ divide $K,J$. These cover the denominators
in the formulas of Section~\ref{sec:arithmetic}. The largest coefficient
is at most $B^{156}$. To check this, the centre coefficient is at
most $\nu J\le B^{129}$. The factors for the ordinary clock tracks
in \eqref{eq:masks} are at most $2^{28}B^{16}$. For the special
table tracks use $h=B^{24}P/U\le B^{24}$ and $T\le B$.
The first track is at most $(2B^{24}+2)2^{16}V$, and the second
at most $2^{16}BV$. This gives the claimed bound, also for the
smaller terms with $V_-$.

Take a fixed list of coefficients $\Gamma$ comprising the following.
\begin{enumerate}
\item Include the clock, centre and word unit coefficients at
$(K,i_0),(K,i_1),(J,i_0)$.
\item For every required additional bare quantity or physical input
of the reader include both coefficients of $\alpha c+\beta w$.
This covers the $Z_j$ and sampling dividends and moduli before taking
remainders, all thresholds, $P_\rho$ and $P_\rho-\widehat H$,
$w$ and $\widehat H+w$. In particular
\[
  \alpha\in\{0,1\}\cup\{B^j,1024\nu B^j:0\le j<128\},\qquad
  0\le\beta\le B^{156}.
\]
The raw input $\widehat H+H_*$ can use separate summands.
\item Include the multipliers for the ordinary renewed main stage,
including $\nu K+1$.
\end{enumerate}
The list has fixed length. Take as word constants all the base-$B$
digits of these coefficients in 180 places, with leading zeros, and
the fixed finite list $0,1,2,3,4,5,D,D^8,D^{12},B,B/2,d,n$.
Additional fixed small integers used for control may be included.

Whenever $z\ge0,\ 2B^{16}z\le Z$ and $\gamma z\le Z$ for a coefficient
$\gamma$, obtain raw $\gamma z$ by starting at zero and repeating
$R\gets BR+ez$ for each of its 180 digit words $e$. Two layers per
digit suffice by parallel multiplication. All intermediates fit by
nonnegativity. This gives the promised 400-layer opening conversion.
It also gives the $\alpha c$ terms, since $c\le 2x$ and
$2\alpha\le K/2$.

The next main centre is $H_*=\nu Kw\le Jw/64$ by
Section~\ref{sec:clock}. The reader can therefore supply the one
missing register $H_*+y'$. For a zero $y'$ the calculation may
simply return $w$.

In the last 400 layers of the old main stage, form all bare data
of the next two stages as raw displacements and extract them.
For a clock register or other fixed multiple of $w$ use the digit
rule directly. For a physical register of a word $e$ the target is
\[
                  \alpha_* w+\beta_* (e w)
\]
with $\alpha_*,\beta_*$ the new centre and word unit coefficients.
First obtain raw $ew$ by variable multiplication. Apply the digit
rule to $w$ and $ew$ in parallel, then add. The same prescription
works for the reader words. Each term is at most $B^{159}w\le Kx/2$,
and $2B^{16}\cdot B^2 w\le Kx$. All $\beta w$ terms satisfy the same
bound, and zero values need only be used within formulas.
This also copies the digits of the coefficients themselves. Thus
there is no need for further lists to describe how to copy those
digits. The new main data wait unchanged while the reader runs.

Let $m=\gcd(x,y)$. Each successful restart preserves $m$ and
decreases the first coordinate by a factor greater than
$B^{64}=2^{512dn}$. Every block, including the last one, takes
$O(n)$ instructions with an absolute constant. Hence once the
initial registers have been supplied the calculation always
terminates, with cost
\begin{equation}\label{eq:descent}
                   O\big(n+\log(x/m)/d\big).
\end{equation}
This includes the transfer and the full cost of all remote
table accesses. A large quotient in the final reader is allowed.

\subsection{An integer calculation for the parameters}

For the moment allow a fixed number of auxiliary natural-number
registers with constants 0 and 1, addition, subtraction truncated at
zero, and branching on zero. Call this the auxiliary machine.
It can compare by truncated subtraction. We will simulate it on
the original model.

\begin{lemma}[Computing the initial coefficients]\label{lem:constants}
Given $d\ge 2^{60}$ the auxiliary machine can compute in $2^{O(d)}$
steps the coefficients of all initial registers of the block.
All are of the form $ax$ except one of the form $Mx+y$ with
$M=\nu K>0$. The machine can include any fixed finite list of
linear combinations of these coefficients with nonnegative
integer coefficients.
\end{lemma}
\begin{proof}
The bounds $D=2^d$ and $n=2^{O(d)}$ make the lengths in bits of
all the required integers at most $2^{O(d)}$. The same holds
for the number of addresses $N$, the table bound $D^{12}+1$,
the Fibonacci indices, the number of steps for producing $P=N!$,
and the exponents in all the power calculations. We give details
because the registers occupied by intermediate integers must have
a fixed count.

On integers with at most $b$ bits, multiplication and division
with remainder take $O((b+1)^2)$ auxiliary steps. For a product
$uv$, repeatedly subtract the largest power of two below or equal
to the remaining $u$, adding the corresponding multiple of $v$ to
the answer. Find it each time by doubling from $1,v$. For division
subtract the largest fitting doubled divisor, adding its weight to
the quotient. The number of outer iterations is at most $b$ in
either case, and there is no need to store the sequence of doubles.
Powers, factorials and Fibonacci numbers are thus obtained by
simple loops. Compute the rows in Section~\ref{sec:arithmetic}
one address at a time by the indicated bounded searches.

Accumulate the table integer by starting at $t=0,Q=1$. To add a
residue $z$ modulo $m_j$, replace
\[
     t\ \gets\ t+Q\big((z-t)Q^{-1}\bmod m_j\big),\qquad
     Q\ \gets\ Qm_j .
\]
Modular differences use nonnegative representatives. The inverse
is obtained by extended Euclid, keeping the coefficient of $Q$
modulo $m_j$. Each step updates the coefficient by subtracting
the quotient times the next coefficient and reducing. The gcd is
one by coprimality. After the first division the number of remaining
divisions is $O(1+\log m_j)$, and $t$ always lies below the
current product $Q\le 2^n$. Thus even the intermediate products have
$2^{O(d)}$ bits. Finally compute the coefficients of the clock and
the word registers by their formulas, extracting the digits by
division. The raw inputs are $x,(\nu K+1)x,\nu Kx+y$. The number
of desired coefficients and the number of their digits in base $B$
are fixed. All loops use a fixed number of registers. This proves
the lemma.
\end{proof}

\subsection{A renewable list}

A remainder cannot exceed its dividend, but the unit in which we
represent an integer can decrease. We decrease the unit by a unimodular
reduction so we can recover the gcd when the simulation ends.

Fix an integer $l\ge65$. In this subsection use the constants
\[
 b=16^{27}(l+4),\quad Q=b^2,\quad W=(l+4)b^4,\quad
 J_0=b^6,\quad V_t=16^{25-t}W\ (0\le t\le24),\quad R=3V_0 .
\]
In particular $(b+1)V_0\le J_0$, $64\le R<J_0$ and $4V_0\le J_0$.
For $x>y\ge0$ write
\[
                \pi(x,y)=(x,2x,\ldots,J_0x,Rx+y).
\]
All coordinates are positive. An opening list with $H_0=J_0$ contains
this list.

\begin{lemma}[Renewal]\label{lem:renew}
From $\pi(x,y)$ a fixed remainder program can return $\gcd(x,y)$
or produce all the lists
\[
            k\pi(w,y'),\qquad 1\le k\le l ,
\]
for a common $w>y'\ge0$ with $Qw\le x$ and
$\gcd(w,y')=\gcd(x,y)$. If a copy $a\pi(x,y)$ is supplied for
any positive integer $a$, the same choices give $ak\pi(w,y')$.
\end{lemma}

\begin{proof}
Consider all quadruples $p,q,r,s$ of nonnegative integers at most
$Q+1$ with $qr-ps=1$. Choose one satisfying
\[
           w=|qy-px|,\qquad Qw\le x,\qquad z=|sy-rx| .
\]
Such a choice exists by putting the $Q+1$ fractional parts
of $jy/x$, $0\le j\le Q$, in $Q$ equal intervals, cancelling
common factors and completing the row as in \eqref{eq:rows}.
It gives $z\le(Q+1)x$ and preserves the gcd. If $w=0$, return
$z$. Otherwise take $y'=z\rem w$.

We verify that these operations, including the choice, really are
available. Call a signed displacement $u$ small when $|u|\le Wx$.
At step $t$ keep it as the pair $V_t x\pm u$. Initially we can
record $x$ by pure multiples, and $y$ by
\[
 (3V_0x+y)\rem(2V_0x)=V_0x+y,\qquad
 (4V_0x)\rem(3V_0x+y)=V_0x-y .
\]
Set $V=V_{t+1}$, so $V_t=16V$. For $0\le m\le b$ and small
$u,v,mu,mu+v$, use
\begin{align*}
 ((16m+5)Vx)\rem(16Vx-u)&=5Vx+mu,\\
 (16Vx-v)\rem(12Vx)&=4Vx-v,\\
 (5Vx+mu)\rem(4Vx-v)&=Vx+mu+v .
\end{align*}
The quotients are $m,1,1$ by $V\ge16W$. The two pure multiples
used are supplied since $(b+1)V_0\le J_0$. Reverse signs for the
other output. This allows retention, addition and sign reversal.
Comparisons give absolute values. To read a nonnegative displacement
without its centre, reduce its positive encoding by $V_t x$.

A fixed coefficient $a<b^j$ costs at most $2j$ such steps when
$au$ is small. Recursively form $\fl{a/b}u$ and retain $u$.
Multiply in parallel by $b$ and $a\rem b$, respectively, then add.
The absolute values of all partial products and sums are at most
$|au|$. For $j=0$ supply zero.

Consequently at step 7 we can have $w,z$ for every proposed choice,
using $Q+1<b^3$, and at step 13 we can test $Qw\le x$ since
$Q(Q+1)\le W$. Make the first successful choice in a fixed order.
Starting again from the step 7 data for that choice, at step 21
we can form all $jw$ for $j\le lJ_0$ and $kz$ for $k\le l$,
since $lJ_0<b^7$. Their sums fit at step 22, by
\[
       lJ_0w\le lb^4x,\qquad lz\le l(Q+1)x\le b^4x .
\]
Thus we have every required pure multiple. For the last coordinate,
locate $i$ by comparing $z\rem((R+1)w)$ with the multiples of $w$.
The remainder is $iw+y'$ with $0\le i\le R$. Use
\[
  \big(kz+k(R-i)w\big)\rem\big(k(R+1)w\big)=k(Rw+y').
\]
Every instruction on positive scaled copies respects common scaling.
The same quadruple and the same $i$ can be selected on the original
copy for all of them. All lists and comparisons in this proof are
finite with sizes depending only on $l$.
\end{proof}

\subsection{Simulating the integer calculation}

\begin{lemma}[Arithmetic on the multipliers]\label{lem:simulate}
For any fixed auxiliary machine there is a fixed choice of $l$
and a fixed remainder program with the following property. Given
$\pi(x,y)$ and unary counters $d,t$, it can simulate $t$ steps
of the machine on $d$ in $O(d+t+1)$ instructions. It either returns
$\gcd(x,y)$ or supplies an unscaled list $\pi(x',y')$ and, for each
output integer $u$, the list $u\pi(x',y')$. Here
$x'\le x$, $x'>y'\ge0$ and $\gcd(x',y')=\gcd(x,y)$.
\end{lemma}

\begin{proof}
One step of the auxiliary machine is a fixed finite collection of
expressions in the old register values, with 0, 1, addition,
truncated subtraction and selection according to whether a
subexpression is zero. The finite control can be recorded by
zero-one flags. After the auxiliary machine halts, freeze its state.

At any point let $a_i$ be the auxiliary values. Use a common integer
$c$ satisfying
\[
                   c\ge64,\qquad 64a_i\le c .
\]
For the current pair retain the lists with multipliers
$1,c,c+1,c+a_i$. At a step apply Lemma~\ref{lem:renew}.
Its early termination always gives the required gcd. Otherwise,
for each coordinate $P$ of the new list we have the products of
$P$ with all old multipliers times $1,\ldots,l$. We will use the
same arithmetic separately on every coordinate. In the next two
paragraphs we suppress the common positive factor $P$, which
commutes with remainders and preserves comparisons.

\paragraph{Recovering a small offset.}
For $u=1$ or $a_i$, and $h\ge1$ with $8h\le l$, we can obtain
$hc\pm u$. First produce
\[
         D_{i,j}=((i+j)c)\rem(j(c+u))=ic-ju,
      \quad i\in\{2h,3h\},\quad j\in\{4h,4h+1\}.
\]
Indeed $ju\le 5hc/64$, and the quotient is one. Then
\[
 D_{3h,4h}\rem D_{2h,4h+1}=hc+u,\qquad
 D_{3h,4h+1}\rem D_{2h,4h}=hc-u
\]
again with quotient one.

\paragraph{Combining offsets.}
Assign weight 8 to an input or constant and three times the sum of
child weights to each compound expression. An expression of weight
$M$ has value $u$ with $64u\le Mc$ by induction. We claim that
$hc\pm u$ are available whenever $h\ge M$ and $Mh\le l$. The base
case was just proved, including zero by using $hc$ itself. For a
sum of children $u,v$ use
\[
        (3hc\pm u)\rem(2hc\mp v)=hc\pm(u+v).
\]
The induction applies at $3h,2h$ by the choice of weight, and
$64(u+v)\le hc$ gives quotient one. Equal signs in the two operands
give the difference. Compare $hc+u$ with $hc+v$, available by the
induction at $h$, to truncate negative differences to zero.
For selection compare the test value at centre $hc$ with $hc$ and
keep the indicated child. This proves the claim.

Choose a fixed $h$ at least all the weights in the initialisation,
transition and output circuits and take $l\ge\max(65,h^2)$.
The next common integer is $c'=hc$, for which $64a_i'\le c'$.
The claim supplies multipliers $c',c'+1,c'+a_i'$ on every coordinate
of the renewed list. In the output step an additional remainder by
$c'P$ extracts $uP$ since $u<c'$. The unscaled list has been
retained as well. There is no need for a register holding $c$.

Start with one renewal to form the copies at $c=64$ with all
auxiliary values zero. Increment one value $d$ times to supply
the input, then initialise the auxiliary state, simulate the $t$
steps and extract the outputs. The choice of $h$ includes the
increment circuit. The number of physical registers and the cost
per simulated step are fixed. Every renewal preserves the gcd
and cannot increase the first coordinate.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:engine}]
Apply Lemma~\ref{lem:simulate} to the machine of
Lemma~\ref{lem:constants}, with $t=2^{C_5(d+1)}$ for a sufficiently
large fixed $C_5$. Unary counters produce $t$ by repeated doubling
in $O(t)$ operations. Use the resulting absolute $H_0=J_0$.
An early answer is already correct. Otherwise write $x',y'$ as
$x,y$ locally. All requested multiples of the new $x$ are now
available. If $y=0$ return $x$, testing this by $(Rx+y)\rem x$.

It remains to attach $y$ to $Mx$ for the single mixed register.
Include $M,M+1,12M,11M+16$ among the output multipliers.
For $a=M,M+1$ use
\[
     a(Rx+y)\rem\big(a(R-16)x\big)=a(16x+y)
\]
since $R\ge64$. Form
\begin{align*}
   U&=M(16x+y)\rem(12Mx)=4Mx+My,\\
   V&=(M+1)(16x+y)\rem((11M+16)x)=5Mx+(M+1)y,\\
   V\rem U&=Mx+y .
\end{align*}
These quotients are one by $0\le y<x$ and $M\ge1$.
Every physical register of the initial block is now present.
The calculation in \eqref{eq:descent} starts with the same gcd and
no larger first operand. Taking $C_0$ large enough for both the
setup cost and $n$ proves the proposition.
\end{proof}

\section{Preparing the list from a few residues}\label{sec:progression}

We seek the opening list of Proposition~\ref{prop:sample}. Two
configurations of residues will suffice. From many well-separated
residues we build an arithmetic progression by repeated differences.
From two very close residues we amplify the gap while keeping a common
centre. Section~\ref{sec:mass} shows that a sufficiently long segment
of small average logarithmic decrease forces one of these constructions.

Fix $H_0\ge2$. All bounds on the number of operands and commands
depend only on $H_0$. Here we can choose them with full knowledge
of the segment. Section~\ref{sec:cert} enumerates the resulting
descriptions. First we reserve enough of the path to ensure that
a nonzero coefficient row cannot accidentally evaluate to zero.

\subsection{Rows and a reserve of Euclidean divisions}

We recall a separation estimate. For a decreasing positive Euclidean
segment $V_j$, if $i\le l$, $a,b$ are nonnegative integers with
$a+b>0$ and $bV_l<V_i$, then
\begin{equation}\label{eq:separate}
                 |aV_i-bV_{i+1}|\ge V_{l+1}.
\end{equation}
Here is a proof. At index $j=i$ start with $(u,v)=(1,0)$.
As long as $j<l$ and $b>q_j a$ for the digit $q_j$, replace
$(a,b)$ by $(b-q_j a,a)$, $(u,v)$ by $(q_j u+v,u)$ and advance
one step. This preserves the absolute difference and the inequality
$V_l(va+ub)<uV_j+vV_{j+1}$. At $j=l$ both $a,b$ cannot be
positive. If the process stops earlier with $a>0$, the difference
is at least $V_{j+2}$. A zero coefficient is immediate.

Hereafter a row means the two signed integer coefficients on a
consecutive Euclidean pair. Taking a remainder subtracts the divisor
row times the actual quotient. Changing from one consecutive pair
to another is unimodular. In particular independence of two rows
does not depend on the pair. We may divide the entire segment and
all its values by one positive number in the analysis.

\begin{lemma}[Reserve]\label{lem:reserve}
Fix a nonnegative integer $E_1$. Suppose $N\ge 2$, $p\ge1$ and, from the
beginning of a segment of length $n'$, every prefix satisfies
\[
                     \log(v_0/v_j)\le p j\qquad (j\le n').
\]
If $n'\ge N(100p)^{E_1+3}$, every nonzero formal row arising in
at most $E_1$ further remainders on $v_0,\ldots,v_N$ has absolute
value at least $v_{n'}$ on this segment. The same holds for
expression trees of depth at most $E_1$, measuring depth by the
number of remainder nodes on a longest path. A further subtraction
of two results is allowed as well. All divisors must be positive.
\end{lemma}

\begin{proof}
Rows on $v_0,v_1$ through $v_N$ have height (maximum absolute
entry) at most $\prod_{i<N}(a_i+1)\le 2^{(p+1)N}$.
A nonzero row of height at most $2^D$, for an integer $D\ge1$,
has absolute value at least $v_{2D+5}$, provided this entry exists.
For opposite signs use \eqref{eq:separate} with $l=2D+4$, since
two steps more than halve the value. Equal signs are immediate.
Thus for one more remainder the quotient is at most
$2^{p(2D+5)}$. Replacing $D$ by $\lceil 10pD\rceil$ bounds the
new height and suffices for a subtraction too. Iteration starting
with $D=\lceil(p+1)N\rceil$ proves the claim.
\end{proof}

In what follows, assuming the reserve means that the segment
$v_0,\ldots,v_N$ has an extension through $v_{n'}$ satisfying the
lemma for the depths in use. The available values have their own
expression trees. We include their initial depths in $E_1$ and
count only the new operations in a construction from those values.
The additional depth depends only on $H_0$. Common normalisation
divides all evaluated values by the same positive unit and leaves
the integer rows unchanged. Thus nonzero rows in the following
constructions never evaluate to zero. When we produce an arithmetic progression
\[
              A,\ A+X,\ \ldots,\ A+H_0 X
\]
with $A>(H_0+1)X>0$ and independent rows for $A,X$, we can
finish as follows. Taking differences by remainders gives
$jX$ for $1\le j\le H_0$, and we will also arrange $(H_0+1)X$.
Reducing the $H_0+1$ displayed entries modulo $(H_0+1)X$ in
some order gives $Y+jX$ for $0\le j\le H_0$, with $Y=A\rem X$.
Independence implies $Y>0$ by the reserve, and $X,Y$ are still
independent. In this last reduction the lower bound on $A$ is
unnecessary once the pure multiples are available.

\subsection{A finite set in one interval}

We need only logarithmically many points in the precision parameter.

\begin{lemma}[Well-separated residues]\label{lem:sparse}
Assume the reserve of Lemma~\ref{lem:reserve} as above.
Suppose a finite set of available values in $[c,2c)$, with $c>0$,
lies in $(0,1]$ and has gaps at least $2^{-P}$, $P\ge1$.
Assume that differences from disjoint pairs of points have
independent rows. If the set has at least $C_4\log(P+2)$ points,
a bounded number of them suffice to produce \eqref{eq:openlist}
in a bounded number of remainders. The two output rows are
independent. Here $C_4$ depends only on $H_0$.
\end{lemma}

\begin{proof}
Take a closest pair at distance $x$. We can take differences of
any two distinct members by using the larger modulo the smaller.
On one side of the pair there are at least half of the remaining
points. Measure their distances $d_i$ from the \emph{farther}
member of the pair. Thus both $d_i$ and $d_i-x$ are available.
Let $L_0=10^4(H_0+2)^2$. Discard distances below $4L_0 x$ and
thin out the others to have gaps of at least $4L_0 x$. This costs
only a constant factor and a constant number of points, since the
original spacing is at least $x$.

Set $J_0=\lceil\log(H_0+1)\rceil$ and $N_0=16^{J_0+2}$.
We first obtain $N_0$ pairs
\begin{equation}\label{eq:pairs}
          A_i,\ A_i+X,\qquad A_i=Z\pm d_i,\quad X=m x
\end{equation}
with common sign and common $Z$, for a positive integer $m$.
The $A_i$ will be within a factor $3/2$, at least $L_0 X$,
and spaced by at least $2L_0 X$.

Put $B=2L_0x$. Group the distances by the intervals
\[
          wB\le d_i<w^2B,\qquad w=2^{2^j},\quad j=0,1,\ldots .
\]
The intervals cover all our distances. Since $d_i\le 1$ and
$x\ge2^{-P}$, at most $O(\log(P+2))$ are needed. Fix one
containing a sufficiently large constant number of distances.

If some $[u,5u/4]$ contains $N_0$ of them, take
$A_i=d_i-x$, $X=x$. Otherwise select $2N_0+3$ distances in
increasing order with consecutive ratios at least 128. This is
possible by taking the smallest remaining distance and discarding
the following factor-128 interval, covered by a constant number
of factor-$5/4$ intervals. Relabel the selected distances
$d_1,\ldots,d_n$ and put $q=\fl{d_n/d_{n-1}}$. Our choice of
group gives the useful inequality
\[
              q<w,\qquad (q+1)B\le d_i\quad(1\le i\le n).
\]

Write $U=d_n$, $V=d_{n-1}$ and $U=qV+R$. Among
$d_1,\ldots,d_{n-2}$ each is at most $V/128$.
At most one lies in $[R/4,4R]$. Thus at least $N_0$ are
all below $R/4$ or all above $4R$. For each of these use
\[
                  (U-d_i)\rem(V-f),\qquad f=0,x .
\]
The dividend is available as the difference of two original
points. In the low case the results are $R-d_i+qf$.
In the high case they are $V+R-d_i+(q-1)f$.
Indeed $(q+1)x\le d_i/L_0$, so both divisions stay on the
indicated side of the same boundary. In the low case the centres
are between $3R/4$ and $R$, and in the high case between
$127V/128$ and $V$. They meet the requirements in
\eqref{eq:pairs}, since consecutive selected distances differ by
at least 127 times the smaller one. This includes $R=0$ in the
high case.

We now double the length of the shift interval $J_0$ times.
Suppose $A_i+jX$ is available for $0\le j\le b$, starting
with $b=1$, and the centres meet the size and spacing bounds
of \eqref{eq:pairs}. Choose one extreme centre as anchor so
that at least half the centres are at distance at least half
the diameter from it. Distances on this side are within a factor
two. Retain at least a third of these within a factor $4/3$.
For each retained centre the differences from the shifted
anchor give
\[
                    D_i+jX\qquad(-b\le j\le b),
\]
where $D_i$ is the positive distance to the anchor. The quotients
are one because all the former entries are within a factor two
and the offsets are much smaller than the gaps. The new centres
$D_i-bX$ have gaps at least $2L_0 X$, are at least $L_0 X$ and
remain within a factor $3/2$, since $b\le 2(H_0+1)$.
They still have the form $Z'\pm d_i$ with common sign.
The new shift interval has length $2b$.

There are enough centres for all steps. In the final family the
unshifted distances $D_i$ are differences of two original points
outside the closest pair. They are independent of $X$ by hypothesis.
The preceding progression argument now gives the whole list, including
the pure multiple $(H_0+1)X$ from a difference. Only the points
and operations involved in the chosen families, anchors and final
outputs have to be used. Their numbers are bounded in terms of $H_0$.
\end{proof}

\subsection{A very small gap}

Here is the complementary construction. Lay out a Euclidean segment
on a line with edge lengths $\log(v_j/v_{j+1})$. Choose a vertex
$h$ and normalise by $v_h$. Write
\[
      W_i=v_{h-i}/v_h,\quad l_i=\log W_i,\quad
      r_i=W_i\rem 1\quad(i\ge1),\qquad W_0=1 .
\]
Thus the $W_i$ increase to the left of the vertex. In this subsection
$k,\lambda$ are positive integers with $k$ sufficiently large and
$2^\lambda\le k\le 2^{2\lambda}$.
Suppose that an edge at distance $d$ from $h$ has length at most
\begin{equation}\label{eq:pivot}
                        k+\lambda(k+d).
\end{equation}
Here distance means the distance to the nearer end of that edge.
On either side the first vertex at or beyond distance $z$ and
the next $b$ vertices then have distance at most
$(k+z)(4\lambda)^{b+1}$, if the segment extends this far.

\begin{lemma}[Amplifying a small gap]\label{lem:tiny}
There is an integer $E_0\ge 4$, depending only on $H_0$, with the
following property. Assume the reserve of Lemma~\ref{lem:reserve}
as above. Take an integer $a\ge k$, put $P=a\lambda^{E_0}$ and
assume \eqref{eq:pivot} with at least $10P$ length on either
side. Suppose two of the values $r_i$, or one such value and 1,
are $C,C+x$ with
\[
               C\ge 2^{-a},\qquad 0<x\le2^{-P}.
\]
For two residues require their $l_i$ to differ by at least $10P$.
Then \eqref{eq:openlist} with independent rows can be produced
using boundedly many Euclidean operands and further remainders.
\end{lemma}

\begin{proof}
We will use bounds of the form $a\lambda^b$ for logarithmic sizes,
where $b$ is fixed independently of $a,k$. Sums of finitely many
such bounds and multiplication by fixed powers of $\lambda$ again
give a bound of this form for large $k$. We first give the argument
for a fixed number of moves, working only with the centre $C$.
This specifies a finite choice of exponents before $E_0$ is chosen.

At a move, assume $-\log C$ and the logarithms of the positive
integers previously used are bounded by $a\lambda^b$. Choose three
consecutive $W_i$ at and just beyond distance
$2a\lambda^b+10\log(10H_0)$. By \eqref{eq:pivot} they are at
most $2^{a\lambda^{b'}}$ for a fixed $b'$.
For any two $A_1>A_2$ of the three and any fixed exponent $c$ we
have, with $c'$ depending only on $c$,
\begin{equation}\label{eq:pairsep}
 |u A_1-v A_2|\ge 2^{-a\lambda^{c'}}
 \quad(1\le u,v\le 2^{a\lambda^c},\ u,v\in\N).
\end{equation}
For consecutive operands use \eqref{eq:separate} down to the first
vertex on the right of $h$ at distance at least $a\lambda^c+1$.
The next vertex is still within $a\lambda^{c'}$ by
\eqref{eq:pivot}. For the outside pair use the intermediate
value $A$ and write $A_1=q_* A+A_2$. The combination is
$u q_* A+(u-v)A_2$. This already suffices if $u\ge v$, and
otherwise the same consecutive estimate applies, since only the
coefficient on the smaller operand needs an upper bound.

Write $A=qC+S$ for each candidate, $0\le S<C$. The $q$ have
logarithms bounded by $a\lambda^{b'+2}$, enlarging $b'$ if needed.
For some fixed $b_1$ at least two candidates have
$S\ge2^{-a\lambda^{b_1}}$. Otherwise
$|q_2 A_1-q_1 A_2|=|q_2 S_1-q_1 S_2|$ contradicts
\eqref{eq:pairsep}, by taking $b_1$ larger than both $b'+2$
and the resulting $c'$ by two. For these two candidates set
\[
         t=\fl{C/S},\quad C'=C-tS,\quad M=qt .
\]
For at least one candidate, with a fixed $b_2$,
\begin{equation}\label{eq:smargin}
                  \min(C',S-C')\ge 2^{-a\lambda^{b_2}} .
\end{equation}
Indeed a failure would give $f=t$ or $t+1$ with
$|fA-(qf+1)C|<2^{-a\lambda^{b_2}}$. Here $t\le2^{a\lambda^{b_1}}$.
Two failures, on eliminating $C$, give coefficients
$f_1(q_2 f_2+1),f_2(q_1 f_1+1)$ in \eqref{eq:pairsep}.
Their logarithms are bounded by $a\lambda^{b_1+3}$. Choose
$b_2$ larger than this exponent and the resulting $c'$ by two.
This proves \eqref{eq:smargin}.

Put $M_0=1$ and make $J=H_0+2$ moves,
replacing $C$ by $C'$ at each one. Write $M_j$ for the successive
multipliers. All bounds needed at the next step are again of the
stated form. Our lower bound on the distance of the three operands
ensures
\[
                    M_j>100(H_0+2)^2 M_{j-1}.
\]
Indeed $M_j\ge q\ge A-1$. Let $D$ be the final centre.
The bounds just proved control the logarithms of all multipliers,
operands, reciprocal margins and reciprocal centres. They also
control the logarithms of the absolute coefficients in the expression
for $D$ in terms of the initial centre and the chosen $W_i$,
by $C'=(1+qt)C-tA$. Choose $E_0$ large enough that all those
logarithms, and their sum with fixed multiplicities in these
$J$ moves, are below $P/10$. This choice is independent of
$a,k$. The bounds on distances used to obtain the estimates
can be included in this choice, so all the required vertices exist.

Retain the shifted values of the centre in the moves. For $f=0,x$
and $d$ a subset sum of earlier $M_i x$, the identity
\[
            (C+d)\rem(A\rem(C+f))=C'+d+Mf
\]
holds. Indeed $d+(M+q)f$ is below both margins in
\eqref{eq:smargin} by $x\le2^{-P}$. This gives the inner
remainder $S-qf$ and keeps the outer quotient equal to $t$.
Starting with $C,C+x$, the available values at the end therefore
include
\[
                     D+\sum_{i\in I} M_i x
                        \qquad(I\subseteq\{0,\ldots,J\}).
\]
All displacements are smaller than $D$.

For independence write $W_i=c_i+b_i W_1$ for $i\ge1$.
The Euclidean recurrence gives $b_i>0$, $0\le c_i\le b_i$,
so
\begin{equation}\label{eq:backcoef}
       W_i/(2W_1)\le b_i\le W_i/W_1 .
\end{equation}
The coefficient of $W_1$ in $r_i$ is also $b_i$.
Denote the signed coefficient of $W_1$ in a row $z$ by $b(z)$.
For a pair of residues, \eqref{eq:backcoef} and the separation in
$l_i$ show that the larger coefficient is at least twice the
smaller. When one value is 1 its coefficient is zero. Hence
$|b(x)|\ge1$ and $|b(C)|\le2|b(x)|$. By the coefficient and
operand bounds in the construction of $D$,
\[
           |b(D)|\le2^{P/2}|b(x)|,\qquad
           D>2^{P/2}x.
\]
Indeed each chosen $W_i$ has $b_i\le W_i$, and all products
and sums used for this estimate were included in the choice of
$E_0$. This proves independence of $D$ and $x$.

It remains to turn the subset sums into consecutive multiples.
Let $S_j$ consist of the subset sums of $M_0,\ldots,M_j$.
Taking differences by one remainder gives $(s-t)x$ for $s,t\in S_J$
with $s>t$. More generally suppose we can do this when each of
$s,t$ is a sum of at most $k'$ members of $S_j$. We can then
use $k'+1$ members of $S_{j-1}$, for $j\ge2$. Indeed, split
each sum into a sum of at most $k'$ terms and one more term,
writing $s=s_1+s_2$ and $t=t_1+t_2$. Use
\[
  ((M_j+s_1-t_1)x)\rem((M_j+t_2-s_2)x)=(s-t)x .
\]
Both operands are available, since one subset sum in each positive
part can include $M_j$, allowing the empty set as needed.
Their displacements from $M_j x$ are smaller than $M_j x/4$,
by the growth condition and $k'\le H_0+1$. This gives quotient one.
After dropping $M_J,\ldots,M_2$ we have $H_0+2$ terms from $S_1$.
In particular we have the pure multiples $i x$ for $1\le i\le H_0+1$,
$(m\pm i)x$ for $0\le i\le H_0$, and $2mx$, where $m=M_1$.

Reduce $D,D+mx$ modulo $2mx$. The larger result $U$ lies in
$[mx,2mx)$. If $U<2(m-H_0)x$, reduce $U$ by $(m-i)x$ for
$0\le i\le H_0$. Otherwise reduce it by $(m+i)x$ for the same
indices. All quotients are one, since $m>3H_0$. The results are
consecutive shifts with step $x$, in some order. Reducing these
modulo $(H_0+1)x$ gives the required second part of the list.
Here $y=D\rem x>0$ by independence and the reserve. The numbers
of moves, subsets and operations are all bounded in terms of $H_0$.
\end{proof}

\section{How much decrease can occur between useful residues?}\label{sec:mass}

Write $w_j=\log(v_j/v_{j+1})$ for the edge lengths in a segment of
$N$ edges. Its mass is $W=\sum_{j<N} w_j$. Two consecutive edges
have sum greater than one. For $k>0$ put
\[
                    U(k)=\sum_{j<N,\ w_j\le k} w_j .
\]
Suppose neither construction in Section~\ref{sec:progression} succeeds.
Raising $k$ to just over $k^2$ roughly doubles $\log k$. We show
that $U(k)$, corrected for the number of edges above the threshold,
at least doubles too. Starting with order $N$ and limited by a total
mass of $pN$, this growth will force $\log N=O(p)$.

\begin{lemma}[One threshold]\label{lem:mass}
Let $\lambda,k$ be integers with $2^\lambda\le k\le 2^{2\lambda}$.
There is a fixed integer $F$ such that for sufficiently large
$\lambda$, with $T=k^2\lambda^F$, every contiguous part of the
segment satisfies
\begin{equation}\label{eq:mass}
       S_{\rm small}\le(1+3/\lambda)S_{\rm large}+T
\end{equation}
unless a bounded construction of \eqref{eq:openlist} with
independent rows is possible. The two sums count mass in that
part on edges of length at most $k$ and greater than $k$,
respectively. We assume the reserve of Lemma~\ref{lem:reserve}
for the segment.
\end{lemma}

\begin{proof}
We first find a vertex at which very few well-separated positions
can have substantial residues. We then use the Euclidean recurrence
to charge the remaining small edges to large ones.

With $E_0$ as in Lemma~\ref{lem:tiny}, set
\[
 P_0=k\lambda^{E_0},\quad
 \kappa=P_0\lambda^2,\quad P=\kappa\lambda^{E_0},\quad
 F=10E_0+60 .
\]
Within the chosen part, test a small edge by requiring that on
every interval starting or ending with it, large mass is at most $\lambda$
times small mass. The small edges failing this test have total
length at most $2S_{\rm large}/\lambda$. Indeed for intervals
starting at the edge, take the leftmost failure, remove a witnessing
interval and continue to its right. The witnesses are disjoint.
For intervals ending at the edge, proceed from the right.

Choose the rightmost small edge passing the test whose left
vertex $h$ has at least $10P$ length on either side. The small
mass to the right of $h$, including the chosen edge, is at most
$2S_{\rm large}/\lambda+20P+3k$, accounting for the failed
tests and the two ends. If there is no such edge this bound
holds for the entire part and suffices. The test gives
\eqref{eq:pivot} throughout the part, since the interval joining
a large edge to the chosen edge contains at most $k+d$ small mass.

Use the normalised $W_i,l_i,r_i$ of the preceding subsection,
with $r_0=0$. Suppose neither construction there succeeds.
For every $i$ we have
\begin{equation}\label{eq:onegap}
                      1-r_i>2^{-P_0}.
\end{equation}
Otherwise use $1,r_i$ and $a=k$ in Lemma~\ref{lem:tiny}.
Call $i$ productive if $r_i\ge2^{-\kappa}$.
Choose a maximal subset of productive positions with mutual
$l$-distances at least $10P$. Its size is $O(\kappa\log(P+2))$.
Indeed all chosen residues have gaps greater than $2^{-P}$ by
Lemma~\ref{lem:tiny} with $a=\kappa$. For differences from any
two disjoint pairs, the largest index has $W_1$ coefficient at
least $2^{10P-1}$ times every coefficient from the other three
points, by \eqref{eq:backcoef}. Thus the two difference rows
cannot be proportional, since both absolute values lie between
$2^{-P}$ and 1. Apply Lemma~\ref{lem:sparse} within each of
$\kappa$ dyadic intervals. By maximality the intervals of radius
$20\kappa$ around all productive positions are covered by intervals
of total length
\begin{equation}\label{eq:coverlength}
                  O(\kappa P\log(P+2))=o(T).
\end{equation}

Write $u_i=l_i-l_{i-1}$ for the successive edge lengths to the
left of the cut, ending at $i=b$. For $1\le j<b$,
\[
       W_{j+1}=q_j W_j+W_{j-1},\qquad
       r_{j+1}=q_j r_j+r_{j-1}-m_j ,
       \qquad 1\le q_j\le 2^{u_{j+1}},\quad m_j\in\N .
\]
The $r_i$ for $i\ge1$ are positive by \eqref{eq:backcoef}
and the reserve. Write $\alpha_i=-\log r_i$. A carry at $j$
means $m_j>0$. By \eqref{eq:onegap} a carry gives
\begin{equation}\label{eq:carrycharge}
              \alpha_j\le u_{j+1}+P_0 ,
\end{equation}
since $q_j r_j\ge1-r_{j-1}$. Mark the carries and also mark
position 1. It is productive since
$r_1=v_{h+1}/v_h\ge2^{-k}$ by the choice of the small edge.

Assign to each mark $j$ the edges $j+1,\ldots,t$, where $t$ is
the next mark or $b$ if there is none. If $t\ge j+2$, then
\[
                  l_t-l_{j+2}\le\alpha_j+1 .
\]
Indeed $r_{j+2}\ge r_j$, and the recurrence gives
$W_t=cW_{j+2}+dW_{j+1}$ and
$r_t=c r_{j+2}+d r_{j+1}$ with the same integers $c\ge d\ge0$,
since no carry occurs strictly between $j$ and $t$.
Thus $W_t\le2cW_{j+2}$ and $1>r_t\ge c r_j$.
Allowing separately for the first two edges, we get an upper
bound of $2k+\alpha_j+1$ on the assigned small mass, valid also
for shorter assignments.

If $\alpha_j>\kappa$, this mark is a carry. Its first assigned
edge is large since $u_{j+1}>\kappa-P_0$ by \eqref{eq:carrycharge}.
The assigned small mass is at most
\[
       u_{j+1}+2k+P_0+1\le(1+1/\lambda)u_{j+1}.
\]
For a productive mark, if the assigned small mass exceeds the
assigned large mass, the entire assigned interval has length at
most $2(2k+\kappa+1)\le20\kappa$, already covered in
\eqref{eq:coverlength}. The assignments are disjoint and only
edge 1 on the left is unassigned. Adding its small contribution
of at most $k$, the covered length and the missed mass on the
right proves \eqref{eq:mass}.
\end{proof}

\subsection{Iteration of the threshold}

Suppose $W\le pN$, $p\ge1$. In the absence of a successful
construction we show $N<2^{C_7p}$ for a constant $C_7$ depending
only on $H_0$. We keep track of both $U=U(k)$ and the count
$m=\#\{j:w_j>k\}$. Set
\[
        \lambda'=2\lambda,\qquad k'=T\lambda^2=k^2\lambda^{F+2}
\]
and write $U',m'$ for the corresponding quantities at $k'$.
Split at each edge longer than $k'$ and apply Lemma~\ref{lem:mass}
to the remaining components. Their large mass sums to $U'-U$,
so
\begin{equation}\label{eq:recumass}
  2\lambda U\le(\lambda+3)U'+\lambda T(m'+1),\qquad
  k(m+1)\le U'+k(m'+1).
\end{equation}
The second inequality counts the edges in the intervening band.
Combine the two quantities by setting
\[
        A=\lambda U+k(m+1),\qquad B=(\lambda-16)A .
\]
Then $4\lambda A\le(\lambda+5)A'$. Indeed the coefficient of
$U'$ on the right after using \eqref{eq:recumass} is
$2\lambda(\lambda+5)$ and that of $m'+1$ is at most
$2\lambda^2T+4\lambda k\le6k'$. Since
$4\lambda(2\lambda-16)\ge8(\lambda-16)(\lambda+5)$, we get
\[
                             B'\ge8B .
\]

Start at a sufficiently large fixed integer $\lambda_0$ with
$k_0=2^{\lambda_0}$ and iterate. At every step
\[
      2^\lambda\le k,\qquad k(2\lambda)^{F+2}\le2^{2\lambda}.
\]
The second inequality propagates by squaring. At least
$\lfloor N/2\rfloor$ edges have length at least $1/2$, whence
$U_0+m_0+1\ge N/4$ and $B_0\ge \lambda_0^2 N/8$.
Take $j$ least with $2^j>24p$. If $k_j\le N$, then
$k_j m_j\le W$ gives
\[
       8^j\lambda_0^2N/8\le B_j\le 3\lambda_j^2 pN .
\]
This contradicts $\lambda_j=2^j\lambda_0$. Thus
$N<k_j\le 2^{2\lambda_j}=2^{O(p)}$, as required.

\subsection{The selected segment}

\begin{proof}[Proof of Proposition~\ref{prop:sample}]
Fix $E$ large enough for the constructions above, including all
selected positions, auxiliary expressions and the final reductions.
These bounds depend only on $H_0$. A proof-side choice among
arbitrarily many points uses only the selected operands. In
particular the proof of Lemma~\ref{lem:sparse} selects only a
bounded subfamily for any actual calculation.

In the interval of \eqref{eq:localbound} the total mass is at most
$p2^r+2$. Take $p'=16p$. There is a vertex in the first half
at which every forward prefix to the endpoint has average mass at
most $p'$. Indeed the number of vertices with a violating prefix
is at most $(p2^r+2)/p'$ by successively taking disjoint witnessing
prefixes from the leftmost violation. From the selected vertex
use $N=\lceil 2^{C_7 p'}\rceil+1$ edges, with $C_7$ as just proved.
Enlarging the constant $C$ in the proposition ensures
\[
                    n/2\ge N(100p')^{E+3}
\]
for $r\ge Cp$. The reserve lemma applies, and the mass bound forces
one of the two constructions. Its chosen operands and outputs are
on the original scale after undoing the common normalisation.
Every positive divisor and listed value is at least $v_{t+n}$,
and the independent rows remain so on the original consecutive
pair. This proves the proposition.
\end{proof}

\section{Which optimality property survives?}\label{sec:optimal}

The Main Conjecture measures difficulty by the input size. For
Euclid's actual division count $\ell$ the situation is different.
The next result also explains why a lower bound of order
$\log\log(a/g)$ does not conflict with Theorem~\ref{thm:worst}.

\begin{theorem}[Exact optimality at every division count]\label{thm:paths}
For any prescribed integers $\ell,g\ge1$, there is one pair $a>b>0$
of gcd $g$ with Euclidean division count $\ell$ on which every
successful run of every correct recursive gcd program over
remainder and the zero test makes at least $\ell$ remainder calls.
This allows unrestricted recursion and nondeterministic choices.
The pair satisfies
\[
               2^\ell-1\le\log(a/g)<2^\ell .
\]
Even if all remainders of all available pairs can be obtained
simultaneously in one round, $\ell-1$ rounds are necessary and
sufficient to generate $g$.
\end{theorem}

\begin{proof}
Choose successive Euclidean quotients by
\[
 q_i=2^{2^i},\qquad v_{\ell+1}=0,\quad v_\ell=g,\qquad
 v_i=q_i v_{i+1}+v_{i+2}\quad(i=\ell-1,\ldots,0).
\]
Take $a=v_0$, $b=v_1$. This is a strictly decreasing path up to zero,
with the stated gcd and length. Since
$q_i\le v_i/v_{i+1}<q_i+1$, the size bounds follow by multiplying,
using $\prod_{i<\ell}(q_i+1)=2^{2^\ell}-1$.

Start with $S_0=\{a,b\}$. Form $S_{i+1}$ by retaining $S_i$ and
adjoining $x\rem y$ for every $x,y\in S_i$ with $y>0$. For
$0\le i<\ell$ the least positive member of $S_i$ is $v_{i+1}$.
For example, at $\ell=4,g=1$ the initial pair is $37385,16644$.
The successive least positive values are $16644,4097,256,1$.

To prove the claim, Euclid supplies $v_{i+1}$ by round $i$.
For the other direction maintain for each $x\in S_i$ a representation
\[
 x=u_x v_i+w_x v_{i+1},\qquad u_x,w_x\in\Z,\qquad
               0\le u_x v_{i+1}\le x\le a .
\]
It holds initially. For $i+1<\ell$, write a new value as
$z=x-Qy$, with $Q\ge0$ and $Qy\le x$, allowing $Q=0$ to retain
an old value. On changing the basis to $v_{i+1},v_{i+2}$ we get
\[
            z=U v_{i+1}+W v_{i+2},\qquad W=u_x-Q u_y .
\]
Both $u_x v_{i+1}$ and $Q u_y v_{i+1}$ lie in $[0,x]$. Hence
\[
 |W|\le a/v_{i+1}<\prod_{j=0}^i(q_j+1)=q_{i+1}-1 .
\]
In particular $(|W|+1)v_{i+2}\le v_{i+1}$. This forces $U\ge0$.
If $U=0$, a positive $z$ is at least $v_{i+2}$. If $U\ge1$, then
$z\ge(U-1)v_{i+1}+v_{i+2}\ge Uv_{i+2}$.
This proves the invariant and the parallel lower bound.
In particular, a sequential derivation needs at least $\ell-1$
remainder calls just to obtain $g$.

We show why one more call is forced. Fix a convergent computation.
Record its distinct remainder equations, including those in
conditions and arguments. Each numerical value used in the computation is an input or a
remainder result, since the vocabulary has no numerical literals. If there are at most $\ell-1$
equations, each must produce a different positive value other
than the inputs. Indeed, retaining only the first occurrences of
such values in order still generates $g$, since zero cannot be
used to produce a new positive remainder.

Set $d_a=0,d_b=1$. For each equation $z=x\rem y$ write
$Q=\fl{x/y}$ and set $d_z=d_x-Qd_y$. The distinct new outputs
make these assignments consistent. For large integers $N$, put
\[
                         \pi_N(x)=Na x+d_x .
\]
Every image exceeds 1. Every equation is preserved with its original
quotient because $0<z<y$ implies $0<\pi_N(z)<\pi_N(y)$ for sufficiently
large $N$. All zero tests are preserved. On the image inputs the
program can therefore follow the same choices and return $\pi_N(g)>1$.
But the inputs $Na^2,Nab+1$ are coprime, a contradiction. The
argument requires only that each converging run on positive inputs
answer correctly. Ordinary Euclid attains the lower bound, including
the last exact division.
\end{proof}

\paragraph{Intrinsic cost.}
In \cite[\S\S4C--4F]{mosch} a certificate is a finite partial
structure generated by the inputs. It records true remainder equations
and tests. Every map preserving them must preserve the answer. For
gcd the output must be generated and mapped to the gcd of the input
images. The intrinsic cost minimises the number of recorded
remainder equations. The same perturbation proof applies to any
such certificate, since its values can be generated in order.
Conversely the Euclidean equations with a zero test on the final
remainder certify the gcd by the gcd recurrence. Thus the intrinsic
cost is exactly $\ell$ here.

For $g>1$ this still holds with a one test, since every positive
generated value is at least $g$. In this vocabulary even certifying
noncoprimeness costs $\ell$. Indeed a certificate for that answer
must contain a failed one test at $g$, since otherwise division
of every value by $g$ preserves all recorded facts. It must therefore
generate $g$, and the perturbation again applies. The Euclidean
certificate with a one test on the output suffices.

Taking $g=2$ and all $\ell$ proves the weak optimality conditions
(4F-3) and (4F-4) of \cite[pp.~150--151]{mosch} with factor one.
The bound (4F-5) fails on every unbounded set of positive pairs.
Recording the run of Theorem~\ref{thm:worst}, including zero tests
on the inputs for free, certifies the gcd in $o(\log\max(a,b))$
facts since every preserving map replays that run.

More generally \cite{cert} gives the exact zero-test cost on all
$a>b>0$ as $\min(\ell,G+2)$, where $G$ counts calls to generate $g$.
With just two registers every correct program needs all $\ell$ calls
on every such input. Three registers allow unbounded savings.

\section{One pass and two passes}\label{sec:stream}

The reduced-input estimate has a useful consequence for lists of
arbitrary length. Suppose the first entry is supplied in register 0.
Replace the halt in Corollary~\ref{cor:copies} by a read. If an entry
remains, the read stores it in a specified register and jumps.
At the end of the stream the read returns a designated register.
Every read costs one instruction. There are no numerical literals
and the reader supplies neither a length nor an index. Registers
other than the first can start undefined.

\begin{theorem}[Streaming gcd in one and two passes]\label{thm:passes}
A single deterministic program with a fixed number of registers
computes the gcd $g$ of any nonempty stream of $n$ natural numbers
in one pass, within
\[
                         O\left(n+\frac{L}{\log(2+L/n)}\right)
\]
instructions. Here $L=\bitlen(a/g)$ for the \emph{first} positive
entry $a$. With one rewind the same bound holds with $a$ the
\emph{least} positive entry. Take $L=1$ for an all-zero stream.
\end{theorem}

\begin{proof}
Use the binary program to update a running gcd. On a halt with
result in slot $i$, read the next input and restart with slots 0
and $i$ interchanged in the naming of the registers. The read puts
the new entry in the slot now named 1. This renaming is part of the
finite control. The binary program tolerates arbitrary contents in
the other slots. Thus the execution costs one initial read plus the
sum of the binary time bounds, with each halt serving as the next read.

Write $g_i$ for the gcd through position $i$, starting at 1.
For $2\le i\le n$ let $x_i=\bitlen(g_{i-1}/g_i)$ if $g_{i-1}>0$
and $x_i=1$ otherwise. The positive ratios telescope, so
$\sum x_i\le n-1+L$. The smaller reduced argument of the binary
program is at most $g_{i-1}/g_i$ when $g_{i-1}>0$. Thus the time
$t_i$ for this update satisfies
$\bitlen(x_i)t_i\le B' x_i$ for an absolute $B'\ge1$.
When an argument is zero this follows from the constant cost
in \eqref{eq:euclid}.

Set $s=1+\fl{L/n}$ and $r=\bitlen(s)$. We claim
\[
                         rt_i\le B'(x_i+s).
\]
It suffices to consider $j=r-\bitlen(x_i)>0$. Then
$j x_i<2^{j-1}2^{\bitlen(x_i)}=2^{r-1}\le s$ and $t_i\le B'x_i$.
Summing, using $r\le s$ and $ns\le L+n$, gives
$r(1+\sum t_i)\le 2B'(L+n)$. This proves the first assertion.

For two passes, find the least positive entry in the first pass,
keeping zero until a positive entry arrives. The comparison in Section~\ref{sec:arithmetic}
uses three registers and at most seven instructions per update.
Use the result as initial accumulator and read the entire stream
again. Including one repeated entry leaves the gcd unchanged.
For these $n$ updates we have $\sum x_i\le n+L$. Using the same
$s$ as before gives $(n+1)s\le 2(L+n)$, so the combined cost
times $r$ is at most $(7+3B')(L+n)$.
\end{proof}

Can a single pass also give a bound in terms of the least entry?
To specify the space requirement exactly, fix the length in advance.
Only the finite control can depend on the length. The work registers
start undefined.

\begin{theorem}[Exact register threshold]\label{thm:last}
Fix $n,k\ge1$. Consider deterministic one-pass programs with $k$
registers that compute the gcd on all positive streams of length $n$.
Such a program with bounded running time on streams ending in $1$
exists if and only if $n\le k$. More precisely,
\begin{enumerate}
\item If $n\le k$, one program computes the gcd on all streams
of $n$ natural numbers within
\[
                 8(n-1)+4\fl{\log u}+2
\]
instructions. Here $u$ is the least positive entry divided by the gcd.
Take $u=1$ if all entries vanish.
\item If $n>k$, for every sufficiently large $A$ there is a single
positive stream of length $n$, with entries at most $A$ and last
entry $1$, on which every such program must make
$\Omega_n(\log\log A)$ remainder calls \emph{before} reading that $1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of the upper bound]
Keep a distinguished entry $x$, initially the first input, and
a set of other occupied slots. Store each new entry $y$ in a free
slot. Ignore a zero $y$. Otherwise replace $x$ by $x\rem y$,
retaining $y$. If the result is zero, discard that slot and make
$y$ the distinguished entry. These instructions preserve the
common divisors of the entries seen. After the first positive input,
$x$ is positive and no larger than any positive entry seen so far.
All slot choices are recorded in the finite control. Each additional
entry costs at most four instructions including the read.

After the last input the program uses one branch to enter the
second phase. If no other occupied slots remain, return $x$ by
the final read. This handles the all-zero case as well.
Otherwise take any other occupied slot, with value $y$.
Replace $y$ by $z=y\rem x$. If $z=0$ discard its slot.
If $z>0$ also replace $x$ by $w=x\rem z$. For $w=0$ discard
that slot and make $z$ the distinguished entry. For $w>0$ retain
both slots with distinguished entry $w$. In this case
$w\le\min(z,x-z)\le x/2$.
Thus in at most four instructions the number of occupied slots
decreases or the distinguished entry at least halves. It never
increases and stays a multiple of the gcd $g$. There are at most
$n-1+\fl{\log u}$ iterations, and the final entry equals $g$.
\end{proof}

For the lower bound put $m=n-1$. When the program reads the final
entry, it overwrites one register. Only $k-1<m$ values from the
prefix can survive. We will show that no choice of these values
and no amount of finite control suffices if the prefix cost is low.

\begin{lemma}[Simultaneous linearity on a box]\label{lem:box}
Let the terms of depth 0 be $0$ and the $m$ coordinates. At each
round keep all terms and allow the remainder of any two of them.
For this lemma put $x\rem 0=x$. For any $h\ge0$ set
\[
               B=(m+8)^{(12+4m)^h}.
\]
There is an integer vector $u$ with $2\le u_i\le B$ such that on
every box
\[
           |x_i-d u_i|\le d\qquad (0\le i<m,\ d\ge1)
\]
of integer inputs with integer $d$, each term of depth at most $h$
is a single linear form $c\cdot x$ with integer $|c_i|\le B$.
Each term is either zero throughout the union of the boxes or
positive throughout.
\end{lemma}

\begin{proof}
At depth 0 take every $u_i=2$. Given $u$ at depth $h$, set
\[
 p=B^4,\quad W=B^5,\quad R=Wp^m,\quad D=2WR,\qquad
 v_i=D u_i+Wp^i .
\]
The new centre satisfies $2\le v_i\le D(B+1)\le B^{12+4m}$.
The box about $dv$ is inside the old box about $dDu$ since
$R+1\le D$.

For every nonzero integer row $c$ of height $\max|c_i|\le B^3$,
$c\cdot v$ is a nonzero multiple of $W$. Otherwise $p^m$ divides
$\sum c_i p^i$. Taking the least index with $c_i\ne0$ then gives
$p\mid c_i$, which is impossible. As $W>mB^3$, the sign of this
row at $v$ persists throughout the new boxes. This also shows
that a row of this height vanishing at $v$ is identically zero.

Consider a new remainder $f\rem g$. If $g(v)=0$ it agrees with
$f$ everywhere on the new boxes. Otherwise $g(u)\ge1$ and
$g(v)\ge Dg(u)-mBR\ge D/2$. No term exceeds the largest input,
so $q=\fl{f(v)/g(v)}\le2(B+1)$. The rows for $f-qg$ and
$g-(f-qg)$ have height at most $(q+2)B\le B^3$. The first is
nonnegative and the second positive at $v$, so these inequalities
hold throughout the new boxes. The first row therefore gives the
new remainder and its zero status is fixed. This proves the induction.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:last}]
Fix $h$ and take $B,u$ from Lemma~\ref{lem:box}. Set
$d=(B+2)^m$ and present the prefix $X=du$.
If a program makes at most $h$ remainder calls before requesting
the next entry, it follows the same branches on every prefix in
the box about $X$. Indeed all tested values are terms of depth
at most $h$. The same slots are defined in each case, and the
next read writes to the same slot. The other $k-1$ registers
are fixed linear forms on this box, counting unused slots as zero.

Evaluate the forms at $X+a$ for $a\in\{0,\ldots,d-1\}^m$.
Each result is a natural number at most $d(B+1)$. Since
\[
                      (d(B+2))^{k-1} < d^m ,
\]
two distinct vectors $a,b$ give the same tuple. By linearity
$Y=X+a-b$ has exactly the same retained values as $X$. It is
still in the box. On appending $d$ the states are identical
immediately after the read. Yet the gcd is $d$ for $X$ and a
proper divisor of $d$ for $Y$, since some coordinate of $a-b$
is nonzero and smaller than $d$ in absolute value. No deterministic
continuation on this state can answer correctly on both inputs.

Consequently more than $h$ remainder calls are forced before
the last read, even on the stream $(X,1)$. Every entry used in
this argument is at most
\[
              d(B+1)\le D_0^{(12+4m)^h},\qquad
              D_0=(m+8)^{2(m+1)}.
\]
For $A\ge D_0$ take
$h=\fl{\log_{12+4m}\fl{\log_{D_0}A}}$.
\end{proof}

For $n\ge k+2$ the counting argument works even with $k$ retained
values. Then the collision occurs \emph{before} the last read and
persists even if the final entry is supplied in a fresh slot.
In either case the time cannot be bounded by any function of $n$
and the least positive entry alone.

\section{Checks and scope}\label{sec:checks}

\paragraph{Provenance.}
I initiated this investigation and directed GPT-6.3-Astra
(OpenAI), used through Codex, to develop the results, formalise
the proofs in Lean 4 with Mathlib, and write and revise the
manuscript. No part of this contribution has been checked and
understood by a human.

\paragraph{Sources.}
The Lean proofs, verification scripts and companion manuscripts
are in \url{https://github.com/jasondavies/remainder-complexity}.
For the proof sources used here see
\href{https://github.com/jasondavies/remainder-complexity/tree/6fcafccda07126e9d1d32d9be227937b0f6e31e7}{revision \nolinkurl{6fcafcc}}.
The \proofsource{docs/VERIFICATION.md}{verification guide} gives
the build and replay commands. The development pins
\proofsource{lean-toolchain}{Lean 4.35.0} and
\proofsource{lake-manifest.json}{Mathlib revision \nolinkurl{56a0058}}.
The \proofsource{docs/CLAIMS.md}{claim index} maps numbered results
to Lean declarations and identifies the written proofs in the appendix.

\paragraph{Formal statements.}
The library uses Lean~4 \cite{lean} and Mathlib \cite{mathlib}.
The names below are relative to \texttt{ShortGCD}. The register
count and finite program are fixed before quantifying over inputs,
scratch registers and speed parameters. The time in
\eqref{eq:allrates}--\eqref{eq:euclid} is the least uniform bound
over scratch contents. Remainder calls are counted separately.

The standalone statement
\proofsource{ShortGCD/Primitive.lean}{\texttt{Primitive.FastGCD}}
imports only Mathlib. The program cannot read the time budget.
An uninitialised read or a zero divisor gives no result.
Corollary~\ref{cor:copies} supplies the three instruction types.
The recursive translation has one body per internal function and
bounds the combined stack lengths by $2k+4$ on every prefix.
The transition count \eqref{eq:ticks} includes the halt.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean entry point \\
\midrule
Register program & \proofsource{ShortGCD/Acceleration/Main.lean}{\texttt{Acceleration.counterexample}} \\
Three instruction types & \proofsource{ShortGCD/Acceleration/Primitive.lean}{\texttt{Acceleration.primitive\_counterexample}} \\
Recursive lower bound refuted & \proofsource{ShortGCD/Acceleration/Main.lean}{\texttt{Recursive.not\_main\_conjecture}} \\
Initialisation and descent & \proofsource{ShortGCD/Acceleration/Initialization.lean}{\texttt{Acceleration.Formal.Seed.engine}} \\
Bounded operands & \proofsource{ShortGCD/Acceleration/Operands.lean}{\texttt{Acceleration.Formal.bounded\_operands}} \\
Bisection & \proofsource{ShortGCD/GreedyProbe.lean}{\texttt{GreedyProbe.bisect}} \\
Exact optimality & \proofsource{ShortGCD/RecursiveCertificate.lean}{\texttt{Evaluation.exact\_optimality}} \\
One and two passes & \proofsource{ShortGCD/Acceleration/Streaming.lean}{\texttt{Acceleration.streaming\_gcd}, \texttt{Acceleration.two\_pass\_gcd}} \\
Register threshold & \proofsource{ShortGCD/Streaming/Capacity.lean}{\texttt{Streaming.capacity}} \\
\bottomrule
\end{tabular}
\end{center}
The \proofsource{paper/deterministic-proof.md}{proof guide} traces the
dependencies and an earlier construction. A companion paper~\cite{lucas}
combines the general bounds with a faster algorithm for repeated
quotients, including consecutive Fibonacci numbers. See
\texttt{Lucas/Main.lean} and \texttt{Lucas/Cover.lean}.

\paragraph{Verification.}
Run \texttt{./scripts/check.sh seeded-gcd} at the project root.
The axiom audit lists only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. The finite checks illustrate the arithmetic
and misleading zeroes in the scan.
Run \texttt{./scripts/replay.sh seeded-gcd} to export the selected
proofs and their dependencies for replay by Lean's kernel, NanoDa
and \texttt{con-ron} in verified mode.

The enormous constants make a practical implementation unlikely. The correspondence between
the formal model and the conjecture merits independent review.
The results in Appendix~\ref{sec:search} have written proofs only.

\appendix
\section{Searching without bisection}\label{sec:search}

What does local search achieve without the scan of Lemma~\ref{lem:bisect}?
Start at $a>b>0$ and put $g=\gcd(a,b)$, $S=\log(a/g)$ and
$\Phi(z)=(1+z)/\log(2+z)$, increasing for $z\ge0$.
For the randomised algorithm a preliminary division would allow
$S=\log(b/g)$ instead.

\begin{theorem}[Trying only the initial interval]\label{thm:det}
A fixed deterministic program $\seed$ trying prefixes of the
Euclidean path has cost $c(a,b)=O(1+\ell)$ and satisfies all of
the following estimates.
\begin{enumerate}
\item For absolute constants $C,\delta>0$ and $X=\log a$,
\begin{equation}\label{eq:gridbound}
 \frac{\#\{1\le b<a:c(a,b)>C\Phi(X)\}}{a-1}
                \le 2^{-X^\delta}\qquad(a\text{ sufficiently large}).
\end{equation}
In particular for every fixed $\alpha>0$,
\[
 \left(\frac1{a-1}\sum_{b=1}^{a-1}c(a,b)^\alpha\right)^{1/\alpha}
                         =O_\alpha(\Phi(X)).
\]
\item On \emph{each} Euclidean path, the number of $i$ with
$v_{i+1}>0$ and $c(v_i,v_{i+1})>C\Phi(S)$ is $O(\Phi(S))$.
\item There is a closed set $E\subseteq[0,1]$ of Hausdorff dimension
at most $1/2$ such that $c(a,b)=O_t(\Phi(S))$ as $b/a\to t\notin E$.
In particular this holds at every irrational $t=[0;a_0,a_1,\ldots]$
satisfying
\begin{equation}\label{eq:regular}
        \liminf_{N\to\infty}
        \frac{\sum_{i<N}\bitlen(a_i)}{N\log N}=0.
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{The trial used at a given scale}

Fix an integer $J\ge\max(4,C_1+2)$ using the local search lemma.
At budget $T=2^j$ put $r=\fl{j/J}$, $n=2^r-8$, $q=q_r$.
Skip trials with $r<5$ or $q=0$. Starting at position $i$, check
for Euclidean termination within $n+1$ divisions. Otherwise run
the level-$r$ search on $[i,i+n]$ and try its offer at speed $d_r$.
The deadline $T$ covers the entire trial, including cleanup.
Guard divisors and check positivity and divisibility as before.

Let $X\ge S$. For some sufficiently large absolute $A$ and all
sufficiently large $X$, at any scale
\[
                   A\Phi(X)\le T\le A' (1+X)
\]
with $A'$ fixed, a failed trial implies
\begin{equation}\label{eq:badprefix}
           v_{i+n+1}>0,\qquad D(i,i+n)>q2^r+2 .
\end{equation}
Indeed $r$ and $q$ are both of order $\log X$. If the first
condition fails the short Euclidean run suffices. Otherwise if
$D(i,i+n)\le q2^r+2$, Section~\ref{sec:cert} applies with $p=q$.
The total cost is at most a fixed multiple of
\[
             2^{C_1(r+1)}+2^r+b_r+1+X/q .
\]
The terms preceding $X/q$ are $o(T)$ and $X/q=O(\Phi(X))$ with
a constant independent of $A$. This proves \eqref{eq:badprefix}.

\subsection{The deterministic program and the two counts}

At scales $T=1,2,4,\ldots$ try $i=0$ and spend $O(T)$ instructions
on the extra trials of the next subsection. Race ordinary Euclid
throughout. As in Section~\ref{sec:deterministic}, the cost through
scale $T$ is $O(T)$ including counters and deadlines.

\paragraph{The integer grid.}
Take $X=\log a$ and the first $T\ge A\Phi(X)$. For $C$ sufficiently
large, $c(a,b)>C\Phi(X)$ implies \eqref{eq:badprefix} at $i=0$.
Each ratio $v_i/v_{i+1}$ is at most $2a_i$. Hence
\[
           \prod_{i<n} a_i > W,\qquad W=2^{q2^r-n}.
\]
Consider the first digit at which the product reaches $W$.
For any preceding word of length $l<n$ and product $P<W$, the
next digit is at least $\lceil W/P\rceil$. The remaining slope is
in $[0,1/\lceil W/P\rceil]$. Composing the preceding maps
$z\mapsto 1/(a_i+z)$ gives a closed interval of length at most
$1/(WP)$, since each map has Lipschitz constant $a_i^{-2}$.
This covers at most $a/(WP)+1$ grid points, including endpoints.

Since $\sum_{m\ge1}m^{-3/2}\le3$, the sums over these words of
length $l$ satisfy
\[
       \sum_{P<W}P^{-1}\le W^{1/2}3^l,\qquad
       \sum_{P<W}1\le W^{3/2}3^l .
\]
Thus the exceptional fraction is at most
\[
             2\cdot3^n(W^{-1/2}+W^{3/2}/a).
\]
Now $n$ is of order $\Phi(X)^{1/J}$ and $\log W$ is of order
$n\log X=o(X)$. This proves \eqref{eq:gridbound}, for example
with $\delta=1/J$. On the exceptional set use
$c(a,b)=O(1+X)$ to get the stated moments.

\paragraph{Starting positions.}
Take the first $T\ge A\Phi(S)$, using $X=S$ for all the suffixes.
Each slow start contributes more than $q2^r$ to the sum of the
decreases on its interval of length $n$. Each edge belongs to at
most $n$ such intervals. The sum of all edge decreases is $S$, so
the number of slow starts is at most $nS/(q2^r)=O(\Phi(S))$.
Enlarging the constant handles bounded $S$.

\subsection{Stability under a fixed initial string of digits}

A favourable prefix need not control longer prefixes of nearby
rationals. Instead, reuse its opening list at several speeds.
For a correct list put $Z=\log(x/m)$. To obtain $m$ in $O(\Phi(Z))$
instructions, restart Proposition~\ref{prop:engine} at $d=2^{60}+l$ for
$l=0,1,\ldots$, with budget $D2^{K l}$, where $K>C_0+1$ is fixed.
Take $D$ large enough that the first $l$ with
$(l+1)2^{K l}\ge 1+Z$ certainly suffices. For large $Z$ this $l$
is of order $\log Z$, and minimality gives
$2^{K l}<2^K(1+Z)/l$. Summing the budgets gives the claim.
The program needs neither $m$ nor $Z$ to schedule the attempts.

At scale $T=2^j$ give each $5\le s\le j$ with $q_s>0$ a budget
of $2^{j-s}$ instructions. Run the level-$s$ prefix search and
checks of Section~\ref{sec:cert}. Try the immediate answer or run the
sequence of speeds on the selected list followed by cleanup.
Keep the guards, deadline and final divisibility check.
The budgets and the cost of forming them sum to $O(T)$.

Fix such an $s$ and put $n_s=2^s-8$. If $v_{n_s+1}>0$ and
$D(0,n_s)\le q_s2^s+2$, the trial succeeds within $O_s(\Phi(S))$
instructions by Section~\ref{sec:cert}, since $Z\le S$ and search
and cleanup cost $O_s(1)$. The first scale allowing this budget
is still $O_s(\Phi(S))$.

For $s\ge5$ with $q_s>0$, consider continued fraction intervals
with $n_s+2$ prescribed digits whose first $n_s$ digits have total
bit length at most $q_s2^s$. Let $G$ be the union of their interiors.
Even rational points in each interior have the prescribed prefix.
Since the digit lengths bound the logarithmic decrease, one fixed
trial suffices throughout a neighbourhood of each $t\in G$.
For an irrational satisfying \eqref{eq:regular}, take $N$ along the
indicated subsequence and $s$ maximal with $n_s+2\le N$. Then
$2^s\asymp N$ and $q_s\asymp\log N$, so eventually the first $n_s$
digits meet the bound and $t\in G$.

\paragraph{Dimension.}
The set $E=[0,1]\setminus G$ is closed. Each irrational $t\in E$
fails \eqref{eq:regular}, so its digits satisfy
$n^{-1}\sum_{i<n}\log a_i\to\infty$.
Fix $\sigma>1/2$ and choose $1<\theta<2\sigma$. A continued
fraction interval with digits $a_0,\ldots,a_{n-1}$ has diameter at
most $(\prod_{i<n}a_i)^{-2}$, by composing the maps
$z\mapsto 1/(a_i+z)$ on $[0,1]$. For the intervals satisfying
$\prod_{i<n}a_i\ge 2^{Mn}$ the sum of the $\sigma$ powers of the
diameters is at most
\[
      \left(2^{-M(2\sigma-\theta)}
          \sum_{m\ge1}m^{-\theta}\right)^n .
\]
Choose $M$ making this geometric ratio below 1. For every $n_0$ the
union of these covers over $n\ge n_0$ contains all irrational
points of $E$. Letting $n_0$ tend to infinity gives zero
$\sigma$-dimensional measure, and the rational points are countable.

This finishes the proof of Theorem~\ref{thm:det}.

\subsection{Reusing random bits}\label{sec:coins}

\begin{theorem}[One random trial per scale]\label{thm:random}
A randomised register program trying one interval per scale computes
the gcd in expected time $O(\Phi(S))$. Every run is correct, takes
$O(1+\ell)$ instructions and uses at most $(1-1/J)\log(1+S)+O(1)$
independent fair bits.
\end{theorem}

\begin{proof}
At scale $T=2^j$ divide $[T,2T)$ into $2^{j-r}$ blocks of length
$2^r$. The first $j-r$ bits of a common random string select a
uniform block. Try its left endpoint with budget $T$, skipping
the finitely many initial trials of insufficient level or score.
Advance ordinary Euclid at least to position $T$, returning the
gcd whenever an advance would pass the end.

The bit count $j-r$ stays fixed or increases by one per scale.
Append a bit to the block number when needed. To locate the start,
multiply by $2^r$ by repeated doubling and add $T$. The unary
costs sum to $O(T)$ through this scale. The last scale reached is
$O(1+\ell)=O(1+S)$, giving both bounds for individual runs.

Through the first $T\ge A\Phi(S)$ the cost is $O(\Phi(S))$.
At this and each later possible scale let $D_T$ be the sum of the
edge decreases in $[T,2T)$ up to the last positive entry. If the
program reaches scale $2T$, the block chosen at $T$ must contain
a prefix of length $n$ with decrease greater than $q2^r$, by
\eqref{eq:badprefix}. Thus at most $D_T/(q2^r)$ blocks permit this.
Counting over all strings, including those on which the program
would already have finished, gives
\[
   T\Pr(\text{reach scale }2T)
         \ \le\ T\frac{D_T}{q2^r\,2^{j-r}}=\frac{D_T}{q}.
\]
This argument uses only the marginal distribution of the choice at
each scale. There is no conditioning on the previous trials.
Since $q$ is at least an absolute positive multiple of $\log S$
for these scales when $S$ is large and $\sum_T D_T\le S$, the
expected cost of all subsequent scales is $O(\Phi(S))$.
\end{proof}

\begingroup
\small\raggedright

\endgroup
\end{document}